\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\hypersetup{pdftitle={First-moment rigidity and controlled dressing of fermion quartet products},pdfauthor={Mark Gladden},pdfsubject={Canonical quartic Hamiltonians, spectral moments, and conditional Green topology}}
\graphicspath{{figures/}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\newtheorem{proposition}{Proposition}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\spec}{spec}

\DeclareMathOperator{\Ch}{Ch}

\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}

\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\ket}[1]{\lvert#1\rangle}
\newcommand{\bra}[1]{\langle#1\rvert}
\newcommand{\expval}[1]{\langle#1\rangle_\Omega}
\newcommand{\hc}{\mathrm{h.c.}}
\title{First-moment rigidity and controlled dressing of fermion quartet products}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{9 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
For an exact charge-two quartet product, canonical fermion Hamiltonians of degree at most four have no interquartet first-moment blocks; an exact variance decomposition gives the sharp cost of violating this restriction. Allowing the ground to dress changes the conclusion. We construct a nearest-neighbor, number-conserving quartic Hamiltonian with four canonical electrons per square-lattice cell whose complete zero-frequency Green matrix has Chern number $-1$ for sufficiently small positive hopping, while its selected ground remains in the gapped product-state phase. A commuting density interaction makes the full first response nonzero: charged-resolvent motion and ground dressing cancel for uncoupled atoms, but give coefficient $1/130$ for the chosen density coupling. A finite-range spectral-filter argument bounds the spatially summed third derivatives, yielding a uniform cubic static error and a quadratic error on the entire imaginary-frequency axis. The many-body gap uses an explicitly cited recent product-ground stability theorem; its threshold is not numerically evaluated. An independently proved dressed-dimer theorem supplies explicit gap and Green-error constants. The local atom is prior art, the Green integer is not identified with Hall response, and no fixed-amplitude all-frequency target replication is claimed.
\end{abstract}
\vspace{0.6em}]

\section{Introduction}
How much electron propagation can coexist with an exactly unchanged interacting product state? For canonical fermions this question depends on the physical operator degree, not just on locality in an auxiliary or projected description. We study a product of four-mode, charge-two states and allow arbitrary number-conserving terms with at most two creations and two annihilations. The central conclusion is a global constraint on the first spectral moment, without assuming that individual terms preserve the product or that an electron-created excitation remains in a one-defect space.

The local ingredients have important precedents. Fidkowski and Kitaev developed the eight-Majorana interaction and antiunitary grading framework~\cite{fidkowski}. He, Wu, Meng, and Lu displayed, up to an onsite phase, precisely the quartet used here in the strong-coupling limit of their bilayer model, together with its half-filled one-body density~\cite{he}. The state and its density are therefore not new. You, Wang, Oon, and Xu studied Green zeros near an interacting atomic product limit~\cite{you}. The atom used below is exactly a shifted, rescaled, even particle-hole transform of their Eqs.~(2)--(3) and of the interaction in Ref.~\cite{fidkowski}, Eq.~(8), not merely a similar local model; Appendix~\ref{app:target} gives the identity. Their Eq.~(4) includes the perturbative dressing of that product by bilinear hopping. Such a dressed ground is outside the exact-eigenstate hypothesis of the present result.

Spectral moments are standard equal-time identities~\cite{freericks,turkowski}. Likewise, covariance kernels and variance objectives are established tools for identifying Hamiltonians with a specified eigenstate~\cite{qi, pakrouski}. Our result identifies an explicit analytic restriction in this particular kernel: the entire interquartet centered quadratic coefficient must vanish. The proof uses a global antiunitary to isolate that coefficient and orthogonal charge-transfer sectors to rule out cancellations between distinct quartet pairs. Relative to the earlier direct-bond hierarchy summarized in Section~\ref{supp:S3}, it removes prescribed one-defect transfer, exact local closure, termwise ground preservation, and two-quartet support. These are changes in hypotheses of the global kernel statement, not independent novelty claims for its elementary consequences.

Green topology must be distinguished from many-body response. Green zeros and the distinction between Green invariants and interacting-state or response topology have been studied extensively~\cite{gurarie,he,bollmann,zhao,pangburn}. Blason and Fabrizio treat poles and zeros within a common framework and explicitly qualify identification of their winding with Hall response when perturbation theory breaks down~\cite{blason}. We do not treat that work as asserting an unconditional response formula. Here topology refers only to the positive-eigenvalue bundle of an invertible Hermitian $G(0,k)$.

The first-moment restriction excludes exact reproduction of a specified nonconstant moment. It does not by itself forbid a topological Green matrix with a constant moment. We prove triviality under exact global closure, then use a standard Schur-complement estimate~\cite{dusson} to quantify the coupling required to evade that conclusion. A finite physical regression and an abstract topological resolvent family serve different purposes and are kept separate throughout.

Allowing the ground to change gives a second, constructive question. We derive the complete first response to hopping about a quartet product with commuting charge interactions. At the centered chemical potential, ground dressing cancels the naive linear static response of uncoupled atoms. A density interaction changes the pair-excitation denominator and makes that response nonzero. Disjoint dressed dimers then provide a fully controlled ordinary-quartic benchmark with an independent many-body gap and uniform full-electron Green error. We then prove a connected square-lattice existence result using an external product-ground gap theorem and a finite-range summable-remainder argument. The resulting integer belongs to the full canonical-electron Green bundle, while the selected many-body ground remains in the gapped product-state phase.

\section{State, degree, and complex moments}\label{sec:setup}
There are $q$ ordered quartets and $m=4q$ canonical complex modes $c_{ia}$, $a=0,1,2,3$. Within each quartet use the ordered occupation basis and set
\begin{equation}\label{eq:state}
\ket g=\frac{\ket{1100}+\ket{0011}}{\sqrt2},\qquad
\ket\Omega=\bigotimes_{i=1}^q\ket{g_i}.
\end{equation}
The occupied mode sets in the two terms are $\{0,1\}$ and $\{2,3\}$. All factors have even parity. We measure all $m$ canonical electrons, with no projection onto a chosen low-energy carrier. In particular,
\begin{equation}\label{eq:grams}
\begin{gathered}
\expval{c_a^\dagger c_b}=\tfrac12\delta_{ab},\qquad \expval{c_a c_b}=0,\\
\ket{p_a}=\sqrt2c_a^\dagger\ket\Omega,\qquad \ket{h_a}=\sqrt2c_a\ket\Omega.
\end{gathered}
\end{equation}
Here and below a single mode index may include its quartet. The column maps $E_p$ and $E_h$ formed by these states are isometries.

By degree at most four we mean a Hermitian, number-conserving normal CAR polynomial with at most four fermion operators per monomial, plus a scalar. Terms may occupy three or four quartets. This physical degree differs from the number of spatial sites in a term. CAR reordering only lowers degree. Fix the chemical potential once and let $H$ denote the generator $H_{\rm phys}-\mu N$. A change in $\mu$ changes the onsite first moment and the charged gaps; it is not made during comparisons.

For the algebraic theorem $\Omega$ need only be an eigenstate. For the ground-state Green function, assume it is a ground state with energy $E_0$ and strictly positive charged excitation operators
\begin{equation}\label{eq:charged}
\mathcal H_p=(H-E_0)|_{N=2q+1},\qquad
\mathcal H_h=(H-E_0)|_{N=2q-1}.
\end{equation}
Neutral degeneracy is irrelevant to the moment identity, although a claimed unique gapped many-body ground requires more than charged positivity.

\subsection{Lehmann definition and the hole transpose}
Let $\ket{r,p}$ and $\ket{s,h}$ be orthonormal charged eigenstates with energies $\epsilon_r^p,\epsilon_s^h>0$. Put
$u_{ra}=\bra{r,p}c_a^\dagger\ket\Omega$ and
$v_{sa}=\bra{s,h}c_a\ket\Omega$. The full matrix is
\begin{equation}\label{eq:lehmann}
G_{ab}(z)=\sum_r\frac{u_{ra}^*u_{rb}}{z-\epsilon_r^p}
 +\sum_s\frac{v_{sb}^*v_{sa}}{z+\epsilon_s^h}.
\end{equation}
Both residue matrices are positive semidefinite Hermitian matrices. Their sum is $I$ by CAR. Thus the matrix-valued spectral measure $d\Sigma$ satisfies
\begin{equation}\label{eq:moment}
\begin{aligned}
G(z)&=\int_\R\frac{d\Sigma(\omega)}{z-\omega}
      =\frac{I}{z}+\frac{M_1}{z^2}+O(z^{-3}),\\
M_1&=\int_\R\omega\,d\Sigma(\omega)=\tfrac12(A-B),\\
A&=E_p^\dagger\mathcal H_p E_p,\qquad
B=(E_h^\dagger\mathcal H_h E_h)^T.
\end{aligned}
\end{equation}
Equivalently, the discontinuity is
$d\Sigma/d\omega=(G^A-G^R)/(2\pi i)$ in the distributional sense, with $G^A=(G^R)^\dagger$. It is a Hermitian matrix discontinuity, not an entrywise imaginary part. Expanding Eq.~\eqref{eq:lehmann}, and using $H\Omega=E_0\Omega$, gives the full complex identity
\begin{equation}\label{eq:commutator}
(M_1)_{ab}=\expval{\{[c_a,H],c_b^\dagger\}}.
\end{equation}
No entrywise real part is taken. This distinction matters for complex hopping: the real-part convention in the displayed moment formula of Ref.~\cite{freericks} is not imported into Eq.~\eqref{eq:commutator}. Appendix~\ref{app:complex} gives the expansion explicitly.

In operator form Eq.~\eqref{eq:lehmann} reads
\begin{equation}\label{eq:resolvent}
\begin{split}
G(z)=\tfrac12\bigl[&E_p^\dagger(z-\mathcal H_p)^{-1}E_p\\
&+\{E_h^\dagger(z+\mathcal H_h)^{-1}E_h\}^{T}\bigr].
\end{split}
\end{equation}
The transpose is retained for complex matrices and for complex $z$; it does not conjugate $z$.

\section{Global first-moment rigidity}\label{sec:rigidity}
\begin{theorem}[Quartet rigidity]\label{thm:rigidity}
Let $H$ be Hermitian, number conserving, and of physical fermion degree at most four. If $H\Omega=E\Omega$, then
\begin{equation}\label{eq:onsite}
(M_{1,\Omega})_{ia,jb}=0\quad(i\ne j),
\end{equation}
where $M_{1,\Omega}$ is the commutator matrix in Eq.~\eqref{eq:commutator}. No closure, frustration freedom, or restriction to two-quartet support is required. If $\Omega$ is a ground state, this is its full spectral moment. For a translation-invariant model with fixed onsite data, it is independent of Bloch momentum in the fixed orbital frame.
\end{theorem}

\subsection{Isolating the centered quadratic}
Write $x_a=c_a+c_a^\dagger$ and $y_a=-i(c_a-c_a^\dagger)$. Let $J$ be complex conjugation in the ordered occupation basis and define
\begin{equation}\label{eq:antiunitary}
U=y_0y_1\cdots y_{m-1},\qquad \mathcal C=(-1)^q UJ.
\end{equation}
The $x_a$ matrices are real and the $y_a$ are imaginary. Since $m=4q$, $U$ is real, $U^2=I$, and conjugation by $U$ fixes $x_a$ while reversing $y_a$. Consequently $\mathcal C$ fixes every Majorana, sends $c_a$ to $c_a^\dagger$, and satisfies $\mathcal C^2=I$. The chosen phase gives $\mathcal C\ket0=(-1)^q\ket{\mathrm{full}}$. Replacing the occupied creators by annihilators in their original order exchanges the two occupied pairs in every quartet with a positive net sign. The even quartet factors introduce no additional interquartet sign. Hence $\mathcal C\Omega=\Omega$.

Expand uniquely in distinct-Majorana monomials:
\begin{equation}\label{eq:grading}
H=eI+H_2+H_4,\qquad
\mathcal C H\mathcal C^{-1}=eI-H_2+H_4.
\end{equation}
Indeed a word of degree $d$ has adjoint sign $(-1)^{d(d-1)/2}$: Hermitian quadratic coefficients are imaginary and quartic coefficients are real. Applying $\mathcal C$ to the eigenstate equation and subtracting therefore gives
\begin{equation}\label{eq:h2zero}
H_2\Omega=0.
\end{equation}
This conclusion does not assume $H$ itself is $\mathcal C$ invariant. Number rotations act orthogonally on Majoranas and preserve each exterior degree. Thus each homogeneous component is separately number conserving, and
\begin{equation}\label{eq:centered}
H_2=c^\dagger Kc-\tfrac12\tr K,\qquad K=K^\dagger.
\end{equation}
At degree six the antiunitary-odd component also contains $H_6$, so this subtraction no longer isolates $H_2$.

\subsection{The moment selects the centered coefficient}
For a distinct-Majorana quartic word, commutation with one Majorana gives a cubic word or zero; anticommutation with a second gives a quadratic word or zero. No scalar remains. By Eq.~\eqref{eq:grams}, every distinct-Majorana quadratic has zero expectation in $\Omega$. Therefore the scalar and quartic components do not contribute to Eq.~\eqref{eq:commutator}, while $H_2$ contributes $K$:
\begin{equation}\label{eq:momentK}
M_{1,\Omega}=K.
\end{equation}

This $K$ is not the bare normal-ordered hopping. With antisymmetrized interaction coefficients,
\begin{equation}\label{eq:normal}
\begin{aligned}
H&=e'+\sum_{ab}t_{ab}c_a^\dagger c_b
 +\tfrac14\sum_{abcd}V_{ab;cd}c_a^\dagger c_b^\dagger c_d c_c,\\
K_{ij}&=t_{ij}+\tfrac12\sum_b V_{ib;jb}.
\end{aligned}
\end{equation}
The second line follows by CAR contraction at density $I/2$. It includes interaction-induced centered quadratic terms. For example, if quartet $\ell$ is distinct from $i,j$, then
\begin{equation}\label{eq:cancel}
(N_\ell-2)(c_{ia}^\dagger c_{jb}+\hc)
\end{equation}
annihilates $\Omega$ and has a nonzero bare hopping contribution $-2(c_{ia}^\dagger c_{jb}+\hc)$. That contribution cancels in $K$ against the half-filled contraction of $N_\ell$. Thus Eq.~\eqref{eq:onsite} does not say that every written hopping coefficient vanishes.

\subsection{Orthogonal charge patterns forbid global cancellation}
For $i\ne j$, the vectors $2c_{ia}^\dagger c_{jb}\Omega$ are normalized. At a fixed ordered pair their channels are orthogonal by Eq.~\eqref{eq:grams}; different ordered pairs have distinct local charge patterns, $+1$ at $i$ and $-1$ at $j$. Onsite quadratics preserve each quartet's charge and cannot contribute to these projections. The squared norm of the charge-transfer component of $H_2\Omega$ is exactly
\begin{equation}\label{eq:pairnorm}
\tfrac14\sum_{i\ne j}\norm{K_{ij}}_F^2.
\end{equation}
Equation~\eqref{eq:h2zero} forces each block to vanish and proves Theorem~\ref{thm:rigidity}. The proof treats the total Hamiltonian, so overlapping terms and arbitrary global cancellations have already been included. Once these blocks vanish, each remaining onsite centered quadratic also annihilates its own $g_i$, because its expectation is zero and different local excited vectors are orthogonal.

\section{Residual cost and exact replication}\label{sec:replication}
\begin{theorem}[Exact reference-state variance decomposition]\label{thm:variance}
Keep the degree, number, and Hermiticity assumptions, but do not require $\Omega$ to be an eigenstate. Set
$h_{2,i}=c_i^\dagger K_{ii}c_i-\tr K_{ii}/2$ and
$v=(H_4-\expval{H_4})\Omega$. Then
\begin{equation}\label{eq:varianceexact}
\begin{split}
\Var_\Omega(H)={}&\tfrac14\sum_{i\ne j}\norm{K_{ij}}_F^2
 +\sum_i\norm{h_{2,i}g_i}^2+\norm v^2.
\end{split}
\end{equation}
Consequently, with $R=(H-\expval H)\Omega$,
\begin{equation}\label{eq:variance}
\tfrac14\sum_{i\ne j}\norm{(M_{1,\Omega})_{ij}}_F^2
\ \le\ \norm R^2=\Var_\Omega(H).
\end{equation}
Equality holds if and only if every $h_{2,i}g_i=0$ and $\Omega$ is an eigenstate of the homogeneous Majorana part $H_4$. The ordered-pair coefficient $1/4$ is sharp.
\end{theorem}
Indeed $u=H_2\Omega$ is $\mathcal C$-odd and $v$ is $\mathcal C$-even. Antiunitarity makes $\langle u,v\rangle$ purely imaginary, so $\norm{u+v}^2=\norm u^2+\norm v^2$. Within $u$, the interquartet transfer states and the different zero-mean onsite residuals are mutually orthogonal. Equation~\eqref{eq:pairnorm} gives Eq.~\eqref{eq:varianceexact}; its nonnegative terms give the equality characterization. Section~\ref{supp:variance} supplies the full argument.

For sharpness, add interquartet Hermitian hopping to an atom that fixes $\Omega$, without an onsite residual. Then $R=H_2\Omega$ consists entirely of the transfer states. This control does not preserve the product ground. The reference variance is neither a fidelity theorem nor a bound on the true ground state's Green function. The equality condition concerns $H_4$ in the unique Majorana grading, not a chosen sum of normal-ordered interaction terms.

\subsection{A dispersive higher-body target}
Consider the four-orbital matrix family
\begin{equation}\label{eq:target}
\begin{aligned}
d(k)&=(\sin k_x,\sin k_y,-1+\cos k_x+\cos k_y),\\
h(k)&=[-d(k)\cdot\sigma]\oplus(-\sigma_z),\qquad W(k)=t h(k),\\
G_*(z,k)&=\tfrac12\bigl[((z-1)I-W(k))^{-1}\\
&\hspace{5em}+((z+1)I-W(k))^{-1}\bigr],\quad t=\tfrac1{20}.
\end{aligned}
\end{equation}
The active two-band block is of the standard Qi--Wu--Zhang type~\cite{qwz}. The earlier sextic construction specified in Section~\ref{supp:S3} realizes this family with the exact quartet product and a uniform all-sector gap at least $1/2$ on resolved finite graphs. The exact rational transfer tables and graph hypotheses are stated there. Appendix~\ref{app:target} specifies the bridge to Eq.~\eqref{eq:target}; the replication argument below needs only the displayed matrix family, not a claim of quartic realizability.

Here $1\le|\spec h(k)|\le3$, $M_{1,*}=W$, and
\begin{equation}\label{eq:gstar}
G_*(0,k)=W(k)(I-W(k)^2)^{-1},\qquad g_*=\tfrac{t}{1-t^2}=\tfrac{20}{399}.
\end{equation}
For the orientation $dk_x\wedge dk_y$ and
$\Ch(P)=(2\pi i)^{-1}\int\tr P[\partial_xP,\partial_yP]\,d^2k$, the positive bundle has Chern number $-1$. It is the negative bundle of $d\cdot\sigma$ plus one constant line. The map $d/|d|$ has degree $+1$: its north-pole preimage is $(0,0)$ with positive orientation. The target's poles are dispersive. Frozen many-body spectra and finite-data matching from other constructions are not asserted for this model.

\begin{corollary}[Exact replication and sharp moment radius]\label{cor:replication}
A quartic Hamiltonian satisfying Theorem~\ref{thm:rigidity}, with the translation-invariant fixed-frame assumptions above, cannot reproduce Eq.~\eqref{eq:target} at all frequencies. Moreover,
\begin{equation}\label{eq:radius}
\inf_{K_0=K_0^\dagger\ \mathrm{constant}}\ \sup_{k\in\T^2}
\norm{K_0-W(k)}=2t=\tfrac1{10}.
\end{equation}
\end{corollary}
Equality of finite-dimensional rational Green functions on an open off-pole complex domain fixes their Laurent coefficients at infinity, contradicting the nonconstant $W(k)$. At $(0,0)$ and $(\pi,\pi)$ the active target blocks differ by $4t\sigma_z$, so every constant has error at least $2t$ at one of those points. The center
$K_0=t\operatorname{diag}(1,-1,-1,1)$ attains this bound because
\begin{equation}\label{eq:errorprofile}
\norm{W(k)-K_0}=t\sqrt{2+2\cos k_x\cos k_y}.
\end{equation}
Its centered onsite field annihilates $g$ and can be added to the local atom without closing the gap. The optimum is therefore attainable by an admissible onsite moment.

The sharp radius in Eq.~\eqref{eq:radius} is a continuous-Brillouin-torus statement; finite-grid radii can be smaller. On a $3\times3$ grid the exact radius is $7t/4$, attained by the active center $3t\sigma_z/4$ with the spectator matched exactly (Section~\ref{supp:S2}). The following finite-lattice variance count is a separate statement.

The four directed nearest-neighbor Fourier coefficients of $W$ each have Frobenius norm $t$. On a resolved periodic square lattice, Eq.~\eqref{eq:variance} consequently requires variance per cell at least $t^2=1/400$ for a quartic reference Hamiltonian matching that moment. Both periods at least three avoid the nearest-neighbor aliasing at issue here. This counting is not asserted for collapsed bonds or self-bonds.

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{moment_distance.pdf}
\caption{Exact first-moment distance on the continuous Brillouin torus to the admissible constant center at $t=1/20$. The maximum $2t=0.1$ follows analytically from two momenta, not from the plotted grid. This is an energy-valued moment error; it is not a zero-frequency Green-error or fidelity bound.}\label{fig:distance}
\end{figure}

Adding finitely many copies of the same quartet to the exact product does not evade Theorem~\ref{thm:rigidity}. The conclusion also holds for a fixed canonical measured subblock. The allowed frame changes preserve the quartet partition; a momentum-dependent encoding is not such a subblock. The result does not exclude other ancillary states, ground dressing, composite observables, or compact-frequency approximation with growing energy scales. Auxiliary-pole representations~\cite{wangpole} and encoded low-energy simulations~\cite{cubitt} do not promise equality of this complete bare-electron resolvent. In particular, Eq.~\eqref{eq:radius} is not a lower bound on $\norm{G(0)-G_*(0)}$.

\section{Closure and necessary leakage}\label{sec:leakage}
The closure and leakage results in this section are finite-matrix statements over a compact parameter space $X$, for example a Brillouin torus. Assume continuous charged-sector families, fixed dimensions, a fixed global electron/bright frame, and a uniform charged gap. At $k\in X$, $A(k)$ and $B(k)$ denote the compressions in Eq.~\eqref{eq:moment}, with holes already in electron coordinates. We require
\begin{equation}\label{eq:constantD}
A(k)-B(k)=D\quad\text{for one fixed matrix }D.
\end{equation}
Real-space onsite structure implies this for ordinary Bloch momentum with fixed onsite data. It does not imply constancy under arbitrary external parameter changes or in an unspecified twist gauge. The finite-volume algebra does not, by itself, construct a thermodynamic Bloch representation.

For a nonsingular $G(0,k)$, write $P_+(k)$ for its positive spectral projector and
$g=\inf_k\min|\spec G(0,k)|>0$. We ask whether the associated complex vector bundle is trivial in class A. Since $-G(0,k)^{-1}$ has negative eigenvalues exactly where $G(0,k)$ is positive, this is the occupied bundle of the usual topological Hamiltonian~\cite{wangyan}. No equality with many-body response or frequency winding is needed here.

\begin{proposition}[Constant-moment closure]\label{prop:closure}
Let $A,B>0$ be continuous finite-matrix families satisfying Eq.~\eqref{eq:constantD}. If
\begin{equation}\label{eq:closed}
G_c=\tfrac12(B^{-1}-A^{-1})
\end{equation}
is nonsingular, its positive bundle is trivial in class A.
\end{proposition}
The inverse difference equals $B^{-1}DA^{-1}/2$, so it is invertible exactly when $D$ is. Choose $M>\norm D/2$ and interpolate
\begin{equation}\label{eq:homotopy}
\begin{aligned}
A_s&=(1-s)A+s(MI+D/2),\\
B_s&=(1-s)B+s(MI-D/2),\qquad 0\le s\le1.
\end{aligned}
\end{equation}
Positivity and the difference $D$ persist. The Hermitian inverse difference stays nonsingular and ends at a constant, proving the proposition without a commutation assumption. If the full bright spaces are invariant under both charged operators, Eq.~\eqref{eq:resolvent} equals Eq.~\eqref{eq:closed} at zero. Thus exact global closure is incompatible with a nontrivial bundle under these hypotheses. An equivariant conclusion would require a separate symmetry check of the frame and homotopy.

\par\vspace{0.4\baselineskip}\noindent\begin{minipage}{\columnwidth}
\begin{theorem}[Leakage estimate]\label{thm:leakage}
Assume $\mathcal H_p(k),\mathcal H_h(k)\ge\Delta I$ uniformly, for $\Delta>0$. Put $P_\alpha=E_\alpha E_\alpha^\dagger$ and
\begin{equation}\label{eq:ell}
\ell_\alpha=\sup_k\norm{(I-P_\alpha)\mathcal H_\alpha E_\alpha},
\qquad \alpha=p,h.
\end{equation}
Then
\begin{equation}\label{eq:leakerror}
\sup_k\norm{G(0,k)-G_c(k)}\le
\varepsilon_{\rm leak}:=\frac{\ell_p^2+\ell_h^2}{2\Delta^3}.
\end{equation}
If Eq.~\eqref{eq:constantD} holds and $P_+$ is nontrivial, necessarily
\begin{equation}\label{eq:necessary}
g\le\varepsilon_{\rm leak},\qquad
\max(\ell_p,\ell_h)\ge\sqrt{g\Delta^3}.
\end{equation}
\end{theorem}
\end{minipage}
\par\vspace{0.4\baselineskip}

In a bright/complement splitting of the particle sector write
\begin{equation}\label{eq:schur}
\mathcal H_p=\begin{pmatrix}A&V_p^\dagger\\V_p&C_p\end{pmatrix},
\quad \Sigma_p=V_p^\dagger C_p^{-1}V_p,\quad S_p=A-\Sigma_p.
\end{equation}
Schur complementation gives $E_p^\dagger\mathcal H_p^{-1}E_p=S_p^{-1}$ and
$0\le\Sigma_p\le\ell_p^2I/\Delta$. Since $\mathcal H_p^{-1}\le I/\Delta$, its compression yields $S_p\ge\Delta I$; also $A\ge\Delta I$. Hence
\begin{equation}\label{eq:residentity}
\norm{S_p^{-1}-A^{-1}}=\norm{S_p^{-1}\Sigma_p A^{-1}}
\le\frac{\ell_p^2}{\Delta^3}.
\end{equation}
The hole estimate, invariance of the norm under transpose, and the two half-weights give Eq.~\eqref{eq:leakerror}. These are standard Schur and resolvent tools~\cite{dusson}.

If $g>\varepsilon_{\rm leak}$, the straight Hermitian homotopy from $G$ to $G_c$ is nonsingular. When $D$ is invertible, Proposition~\ref{prop:closure} trivializes the bundle. When $D$ is singular, $G_c$ is singular, already contradicting the same norm margin. Both cases prove Eq.~\eqref{eq:necessary}.

The coupling $\ell$ has energy units, whereas $g$ has inverse-energy units. It is not an eigenvector occupation probability. A proposed quartic model with its own independently proved $\Delta\ge1/2$ and $g\ge20/399$ must have
\begin{equation}\label{eq:numericfloor}
\max(\ell_p,\ell_h)\ge\sqrt{5/798}\simeq0.07916.
\end{equation}
The sextic comparator's gap cannot be transferred to an unconstructed quartic model. If a same-frame approximation has error $\eta<g_*$ at zero, replace $g_*$ by $g_*-\eta$. Large coupling is necessary, not sufficient; the constant in Eq.~\eqref{eq:leakerror} is not claimed optimal.

\section{Physical constraints beyond positive matrices}\label{sec:separation}
\begin{proposition}[Zero centered moment]\label{prop:zero}
Under the quartic exact-product ground hypotheses, if the centered quadratic matrix $K$ vanishes, then $G(0)=0$, even with nonzero bright--complement coupling.
\end{proposition}
Now $H=eI+H_4$ is $\mathcal C$ invariant. The antiunitary maps the complete particle sector to the hole sector and $E_p$ to $E_h$. It complex conjugates their compressed inverse matrices. These are Hermitian, so the additional electron-coordinate transpose in Eq.~\eqref{eq:resolvent} makes the two zero-frequency contributions equal and opposite. This familiar symmetry mechanism is consistent with Green-zero precedents~\cite{you,xu}; its role here is to rule out a misleading realization claim.

\begin{proposition}[Uniform scalar field]\label{prop:scalar}
Under the same physical hypotheses, if $K=\kappa I$ on all modes, then $G(0)$ is positive definite for $\kappa>0$, negative definite for $\kappa<0$, and zero for $\kappa=0$. Its positive bundle is therefore full or empty in the fixed electron frame, regardless of leakage.
\end{proposition}
Here $H_2=\kappa(N-2q)$. In common particle coordinates, charge conjugation identifies the two charged operators with $Q+\kappa I$ and $Q-\kappa I$, where $Q$ is the restriction of the even part minus $E_0$. Charged positivity gives $Q>|\kappa|I$, and the full compressed resolvents obey
\begin{equation}\label{eq:scalarG}
G(0)=\kappa E_p^\dagger(Q^2-\kappa^2I)^{-1}E_p.
\end{equation}
The middle operator is positive definite and $E_p$ is an isometry, proving the assertion. This pointwise argument also applies to continuous families. It does not exclude nonuniform quartet-dependent scalar fields or general flavor-dependent onsite stabilizers.

An abstract positive-sector family with zero first moment does attain a quadratic Green correction and a nontrivial bundle. Section~\ref{supp:S5} gives its formula, proof, and scaling plot. Proposition~\ref{prop:zero} excludes its realization in this physical zero-moment scaffold: it establishes an exponent in the relaxed matrix class, not a physical quartic model or optimal Schur coefficient.

\subsection{A separate finite physical regression}
A literal quartic Hamiltonian on three quartets supplies a different check. It contains the onsite atom of Appendix~\ref{app:target}, complex charge-assisted hopping on adjacent and nonadjacent pairs, density products, a three-quartet quartic term, and allowed onsite centered fields. Every added support operator annihilates the product on its support. If $Q_i=I-\ket{g_i}\bra{g_i}$, a Hermitian perturbation $V_S$ of norm at most $b_S$ therefore obeys
\begin{equation}\label{eq:support}
V_S\ge-b_S\bigl(I-\prod_{i\in S}(I-Q_i)\bigr)
\ge-b_S\sum_{i\in S}Q_i.
\end{equation}
The complete Hamiltonian and coefficients in Section~\ref{supp:S4} give site budgets $(13,17,11)/100$, hence
\begin{equation}\label{eq:physicalgap}
H\ge\tfrac{83}{100}\sum_iQ_i
\ge\tfrac{83}{100}(I-\ket\Omega\bra\Omega).
\end{equation}
This is an analytic all-sector bound and gives a unique product ground. The accompanying finite replay diagonalizes all $4096$ states by charge, uses the complete $792$-dimensional particle and hole sectors, and tests all twelve electron channels. It checks the onsite moment, nonzero leakage, the full Lehmann identity, and the Schur comparison. Removing the onsite odd fields restores $G(0)=0$; omitting the hole transpose fails the complex test. These checks do not establish a two-dimensional quartic topological model.

\section{Controlled density-assisted dressing}\label{sec:dressing}
The exact-product hypothesis is now relaxed. Write $Z_i=N_i-2$ and use the same normalized atom $H_{{\rm at},i}$. On a simple finite graph of maximum degree $d_{\max}\ge1$, let
\begin{equation}\label{eq:densitybase}
\begin{split}
H_J&=\sum_iH_{{\rm at},i}+J\sum_{\langle ij\rangle}Z_iZ_j,\\
V&=\sum_{\langle ij\rangle}(c_i^\dagger T_{ij}c_j+\hc),
\qquad H(t)=H_J+tV.
\end{split}
\end{equation}
Every edge has distinct endpoints and is counted once; $T_{ij}$ is an arbitrary complex $4\times4$ matrix. These are ordinary number-conserving terms of physical degree at most four. Since $|Z_iZ_j|\le2(Q_i+Q_j)$ and the base terms commute,
\begin{equation}\label{eq:densitygap}
H_J\ge(1-2d_{\max}|J|)\sum_iQ_i.
\end{equation}
For $|J|<1/(2d_{\max})$ this gives its own unique product ground and all-sector gap. In each finite graph the ground branch is analytic near $t=0$. No volume-uniform perturbation radius is inferred from that statement.

\begin{theorem}[Complete first Green response]\label{thm:response}
Assume the finite graph is simple with maximum degree $d_{\max}\ge1$, every edge is counted once, and $1-2d_{\max}|J|>0$. At centered chemical potential let $\mathsf T$ be the full Hermitian hopping matrix of $V$. For every fixed $z$ in the common full charged-resolvent domain
\begin{equation}\label{eq:responsedomain}
z\in\rho(\mathcal H_p(0)),\qquad -z\in\rho(\mathcal H_h(0)),
\end{equation}
with all canonical electrons and both complete charged sectors retained,
\begin{equation}\label{eq:firstresponse}
\begin{gathered}
\left.\partial_tG(z;t)\right|_{t=0}=F_J(z)\mathsf T,\\
F_J(z)=\frac{(4-J)z^2-J}{2(2-J)(z^2-1)^2}.
\end{gathered}
\end{equation}
where $\rho$ denotes the resolvent set. The domain includes the entire imaginary axis, including zero. The base Green matrix is $G(z;0)=zI/(z^2-1)$ there. The rational $F_J$ is the meromorphic continuation of this derivative, with possible poles only at $\pm1$; no pointwise derivative at other real charged eigenvalues is asserted.
\end{theorem}
A single electron or hole costs energy one under $H_J$, while each component of $V\Omega$ costs exactly $2-J$. Hence
\begin{equation}\label{eq:groundderivative}
E'(0)=0,\qquad \psi'(0)=-\frac{V\Omega}{2-J}.
\end{equation}
Differentiating the complete Lehmann expression gives
\begin{equation}\label{eq:responseparts}
\begin{split}
F_J(z)={}&\tfrac14\bigl[(z-1)^{-2}+(z+1)^{-2}\bigr]\\
&+\frac{(z-1)^{-1}-(z+1)^{-1}}{2(2-J)}.
\end{split}
\end{equation}
The first line is charged-resolvent motion; the second is the change of the electron source amplitudes through $\psi'(0)$. Section~\ref{supp:response} derives both terms, including their complex hole transpose. At zero frequency,
\begin{equation}\label{eq:staticresponse}
c_J:=F_J(0)=-\frac{J}{2(2-J)},\qquad
F_0(z)=\left(\frac{z}{z^2-1}\right)^2.
\end{equation}
For $J=0$, the static terms $+\mathsf T/2$ and $-\mathsf T/2$ cancel. Keeping only one of them gives an incorrect linear static response for this number-conserving model. This comparison does not refute a different source model or its separately derived symmetry conclusions~\cite{you}.

An onsite term $t\sum_i c_i^\dagger A c_i$, with $A=A^\dagger$, $\tr A=0$ and $c_i^\dagger Ac_i g_i=0$, adds the first derivative
$(z^2+1)A/(z^2-1)^2$ onsite on the same full-resolvent domain and does not dress $\Omega$ at this order. Chemical potential must remain explicit: for $H-\mu(N-2q)$ with the same charge ground and positive charged gaps for all sufficiently small couplings on the selected branch, replace $z$ by $z+\mu$ in both Eqs.~\eqref{eq:responsedomain} and~\eqref{eq:firstresponse}. The rational continuations do not enlarge either physical derivative's domain. At $J=0$ the static offsite derivative is then $\mu^2\mathsf T/(\mu^2-1)^2$, not generally zero.

At $\mu=0$, $H_J$ is $\mathcal C$-even and the centered quadratic perturbation is $\mathcal C$-odd. For its unique ground branch,
\begin{equation}\label{eq:staticoddness}
G(0;-t)=-G(0;t).
\end{equation}
Thus the next possible static term after Eq.~\eqref{eq:staticresponse} is cubic. Without a uniform remainder estimate, oddness alone does not control a thermodynamic limit.

\subsection{A gapped dressed dimer benchmark}
On one pair of quartets put
\begin{equation}\label{eq:dimer}
\begin{gathered}
H_d(t)=H_{{\rm at},A}+H_{{\rm at},B}+JZ_AZ_B+tV_d,\\
V_d=c_A^\dagger Tc_B+\hc,\qquad B=\norm{V_d}=\norm T_1,
\qquad |J|\le\tfrac14.
\end{gathered}
\end{equation}
Here $\norm T_1$ is the sum of singular values. For $T\ne0$,
$\norm{V_d\Omega_d}^2=\norm T_F^2/2>0$, so the ground genuinely dresses according to Eq.~\eqref{eq:groundderivative}.

\begin{theorem}[Full-electron dimer control]\label{thm:dimer}
For real $|t|<1/(2B)$, the dimer ground is unique, has charge four, and its all-sector gap obeys
\begin{equation}\label{eq:dimergap}
\Delta_d(t)\ge1-2B|t|.
\end{equation}
Set $x=4B|t|$, $a(z)=z/(z^2-1)$, and
$\mathsf T_d=\left(\begin{smallmatrix}0&T\\T^\dagger&0\end{smallmatrix}\right)$.
For $x<1$ the complete eight-electron Green matrix satisfies
\begin{equation}\label{eq:dimeraxis}
\sup_{\omega\in\R}\norm{G_d(i\omega;t)-a(i\omega)I_8
-tF_J(i\omega)\mathsf T_d}
\le\frac{8x^2}{1-x},
\end{equation}
whereas at zero frequency
\begin{equation}\label{eq:dimerstatic}
\norm{G_d(0;t)-tc_J\mathsf T_d}\le\frac{8x^3}{1-x^2}.
\end{equation}
These estimates and the gap remain uniform for any number of disjoint identical dimers. If $T=0$, the constant model is immediate without dividing by $B$.
\end{theorem}
The commuting base dimer has gap at least one: one excited atom costs at least one, and two cost at least $2-4|J|\ge1$. Weyl's bound proves Eq.~\eqref{eq:dimergap}. For the Green estimates, complexify $t$ on $|t|\le1/(4B)$. The ground Riesz projection has norm at most two, and each complete charged resolvent has norm at most two uniformly on the imaginary axis. CAR then bounds the holomorphic Green matrix by eight. Cauchy's coefficient bounds give Eq.~\eqref{eq:dimeraxis}; oddness removes the even coefficients and gives Eq.~\eqref{eq:dimerstatic}. Section~\ref{supp:dimer} supplies the spectral-circle argument and the direct-sum extension.

For $|t|\le1/(8B)$, these bounds simplify to $\Delta_d\ge3/4$, an imaginary-axis error at most $256B^2t^2$, and a static error at most $(2048/3)B^3|t|^3$. They include every canonical electron channel and the actual dressed ground energy. No bright-space truncation or sextic-comparator gap is used. A dimer is the periodic unit cell, so its Bloch Green matrix is constant and its nonsingular positive bundle is trivial.

\section{A connected quartic Green bundle}\label{sec:connectedcandidate}
The density-assisted coefficient gives a local connected realization once the gap and thermodynamic remainder are controlled. Choose
\begin{equation}\label{eq:connectedconstants}
J=-\tfrac1{32},\qquad \alpha=c_J=\tfrac1{130},\qquad
h_0=\operatorname{diag}(1,-1,-1,1).
\end{equation}
With $c_x=|\Lambda|^{-1/2}\sum_k e^{ik\cdot x}c_k$, put
\begin{equation}\label{eq:links}
T_x=\tfrac12(-\sigma_z+i\sigma_x)\oplus0_2,
\qquad T_y=\tfrac12(-\sigma_z+i\sigma_y)\oplus0_2.
\end{equation}
Then $h(k)=h_0+h_{\rm off}(k)$ from Eq.~\eqref{eq:target}, where
$h_{\rm off}=\sum_{\nu=x,y}(T_\nu e^{ik_\nu}+T_\nu^\dagger e^{-ik_\nu})$.
The physical Hamiltonian is
\begin{equation}\label{eq:connectedcandidate}
\begin{split}
H(t)={}&\sum_xH_{{\rm at},x}+J\sum_{\langle xy\rangle}Z_xZ_y\\
&+t\sum_{x,\nu=x,y}(c_x^\dagger T_\nu c_{x+e_\nu}+\hc)
+\alpha t\sum_xc_x^\dagger h_0c_x.
\end{split}
\end{equation}
It has four physical modes per cell and only onsite or nearest-neighbor terms of CAR degree at most four. The onsite field annihilates $g$. No auxiliary band, projected carrier, or momentum-local interaction is introduced.

\begin{theorem}[Connected full-electron Green bundle]\label{thm:connected}
Using the product-ground stability theorem of Teufel~\cite[Theorem~3.9(a)]{teufel}, there are $t_{\rm gap}>0$ and finite constants $C_2,C_3$ with the following properties. For $|t|\le t_{\rm gap}$, Eq.~\eqref{eq:connectedcandidate} has a selected pure bulk ground branch with GNS gap at least $9/16$. Separate application on simple square tori with both periods at least three and each unoriented bond counted once gives unique finite-volume grounds and the same all-sector gap. On
$I'=[-t_{\rm gap}/2,t_{\rm gap}/2]$, its complete four-electron Bloch Green matrix satisfies
\begin{equation}\label{eq:connectedaxis}
\sup_{\eta\in\R,k}\norm{G_t(i\eta,k)-a(i\eta)I_4-tL(i\eta,k)}
\le C_2t^2,
\end{equation}
where $a(z)=z/(z^2-1)$ and
\begin{equation}\label{eq:connectedleading}
L(z,k)=F_J(z)h_{\rm off}(k)
+\alpha\frac{z^2+1}{(z^2-1)^2}h_0.
\end{equation}
At zero frequency,
\begin{equation}\label{eq:connectedcubic}
\sup_k\norm{G_t(0,k)-\alpha t h(k)}\le C_3|t|^3.
\end{equation}
Choose $t_{\rm top}>0$ strictly below
\begin{equation}\label{eq:topinterval}
\min\left\{\frac{t_{\rm gap}}2,\sqrt{\frac{\alpha}{2C_3}}\right\},
\end{equation}
omitting the second restriction if $C_3=0$. For $0<t<t_{\rm top}$, the positive Green bundle has Chern number $-1$ in the convention of Eq.~\eqref{eq:gstar}, and its spectral margin is at least $\alpha t/2$.
\end{theorem}
The external input is a recent preprint theorem, not an independently reproved or Lean-certified gap result. Section~\ref{supp:connected} states its application and supplies the standard finite-range locality, cocycle and core arguments replacing the needed foundational interfaces cited there to an in-preparation companion. Neither $t_{\rm gap}$ nor $t_{\rm top}$ is numerically evaluated. The bulk statement concerns the selected spectral-flow branch, not uniqueness among all algebraic ground states.

Here is the proof structure. The reference interaction obeys
$H_J\ge(3/4)\sum_xQ_x$. Both hopping links have norm one. In a rooted exponential interaction norm one can take
$\nu=2\alpha+16e$ for the perturbation, so the cited theorem supplies
$t_{\rm gap}=(3/4)/(4C_*\nu)$ with gap at least $9/16$.
These are local interaction bounds, not a smallness assumption on an extensive total operator norm.

For a common gap $\Delta$, choose a smooth even cutoff $\chi$ vanishing on $|E|\le\Delta/4$ and equal to one on $|E|\ge\Delta/2$. The inverse Fourier kernel $w_\eta$ of $\chi(E)/(i\eta-E)$ has every absolute polynomial time moment, uniformly in $\eta$. With full physical dynamics $\tau_u^t$, define
\begin{equation}\label{eq:filtergreen}
\begin{gathered}
\mathcal R_{t,\eta}(A)=\int_\R w_\eta(u)\tau_u^t(A)\,du,\\
G_t(i\eta;xa,yb)=\omega_t\!\left(\{c_{xa},\mathcal R_{t,\eta}(c_{yb}^\dagger)\}\right).
\end{gathered}
\end{equation}
This is the exact full Lehmann matrix; after dressing no half-weight Gram or bright-space closure is assumed.

Finite-range graded Lieb--Robinson bounds~\cite{nsy} and Duhamel differentiation give derivative shells whose light-cone volume grows polynomially in $|u|$. Integrating those bounds against $w_\eta$, and transporting by the even spectral flow, gives rapidly localized odd source operators through three coupling derivatives. Odd local approximants in disjoint balls anticommute. Thus the Green derivatives decay faster than any spatial power, uniformly in volume. Summing in separation before taking the Fourier transform proves Eq.~\eqref{eq:connectedaxis}. Charge conjugation gives $G_{-t}(0)=-G_t(0)$ on the selected branch. The summed third derivative then gives Eq.~\eqref{eq:connectedcubic}. Section~\ref{supp:connected} gives the shell estimates, filter bounds, and the separate torus-to-bulk $\ell^1$ convergence argument.

Since $\min|\operatorname{spec}h|=1$, the straight Hermitian homotopy from $G_t(0,k)$ to $\alpha t h(k)$ is invertible on Eq.~\eqref{eq:topinterval}. Its positive bundle is the negative band of $d\cdot\sigma$ plus a constant spectator line, with Chern $-1$. The Green margin closes at $t=0$, even though the many-body gap stays open. The selected state is connected to the product by a gapped, charge-preserving quasi-local path; no nonzero Hall response or nontrivial many-body phase is inferred.

At zero frequency only, the rational comparator with scale $s=\alpha t$ obeys
\begin{equation}\label{eq:smallscale}
\norm{G_{*,s}(0,k)-s h(k)}\le\frac{27s^3}{1-9s^2},
\qquad 3s<1.
\end{equation}
Together with Eq.~\eqref{eq:connectedcubic}, this is a uniform cubic comparison to a shrinking static target. It gives neither the fixed inherited scale $s=1/20$ nor equality at all frequencies. Known local Green-zero models~\cite{bollmann} are important precedents; the model-specific statement here is the canonical four-mode quartic construction and its complete-electron control, not a claim of the first local Green/response mismatch.

\section{Evidence, scope, and open problem}\label{sec:evidence}
Theorems~\ref{thm:rigidity} and~\ref{thm:variance} have arbitrary-volume analytic proofs above. The complete first response and the dimer estimates are analytic results with their additional hypotheses; Sections~\ref{supp:variance}--\ref{supp:dimer} give their proofs. Independent eight-mode exact and numerical checks support the response coefficients. The connected thermodynamic conclusion instead uses Theorem~\ref{thm:connected} and the analytic proof in Section~\ref{supp:connected}. Sections~\ref{supp:S6} and~\ref{supp:verification} distinguish the inherited and current analytic, exact, numerical, and formal evidence. Finite CAR, complete-Fock, complex-moment, and same-phase Fourier checks support signs and implementations rather than replace those proofs.

The inherited DRE4 Lean certificate covers the earlier direct-bond hierarchy and sextic finite-graph gap and ground (Section~\ref{supp:S7}); those modules were not freshly compiled. The seven-module local pass07 certificate and a five-module extension were replayed here. Besides the local CAR/FK checks, the extension proves an abstract antiunitary norm decomposition and an explicitly constructed finite Gram-projection bound with equality conditions. It also checks the supplied rational response identities and scalar remainder arithmetic. The physical arbitrary-volume CAR and moment identifications, Lehmann differentiation, Riesz estimates, and thermodynamic or topological arguments remain analytic, not formalized. Section~\ref{supp:verification} specifies the exact boundary.

For an exactly unchanged ground, the remaining physical question is precise. Can an exact quartet-product ground of a canonical quartic Hamiltonian, with an allowed onsite charge-conjugation-odd stabilizer beyond the uniform scalar case and sufficient coupling to complementary charged states, support a nontrivial complete Green bundle? An appropriate flavor-dependent nonscalar onsite stabilizer is one precise candidate; nonuniform quartet scalar fields are not settled by Proposition~\ref{prop:scalar}. The estimates leave the physical possibility open and do not supply it. Allowing a dressed ground, changing the local state, or changing the measured observable changes the problem. Projected target-state embeddings~\cite{shiraishi} and auxiliary or encoded models~\cite{wangpole,cubitt} require separate control of physical fermion degree and canonical electron amplitudes before they can answer it.

The contribution is the global centered-moment restriction, its exact variance refinement, and a controlled connected full-electron Green bundle after density-assisted dressing. A nonlocal momentum-quartet control in Section~\ref{supp:boundary} further separates physical degree from real-space locality and the placement of the product factors. Antiunitary grading, moment sum rules, covariance kernels, Schur corrections, and gap-preserving homotopies remain credited background. No priority claim follows from the absence of an exact match among the inspected sources. The rigidity theorem does not imply a universal two-body topology prohibition, a fixed-frequency approximation floor, or a new many-body response formula.

\appendix
\section{Complex moments and Bloch frames}\label{app:complex}
Expansion of Eq.~\eqref{eq:lehmann} gives
\begin{equation}\label{eq:complexexpand}
\begin{split}
(M_1)_{ab}={}&\bra\Omega c_a(H-E_0)c_b^\dagger\ket\Omega\\
&-\bra\Omega c_b^\dagger(H-E_0)c_a\ket\Omega.
\end{split}
\end{equation}
Expanding $\{[c_a,H],c_b^\dagger\}$ and applying $H$ to the outer ground bra or ket gives exactly this expression. Hermiticity implies $M_1^\dagger=M_1$, not that all its entries are real. For example the onsite stabilizer $i\alpha(c_0^\dagger c_1-c_1^\dagger c_0)$ annihilates $g$ and contributes $K_{01}=i\alpha$. Taking entrywise real parts loses that moment. The accompanying four-mode regression tests the complex spectral residues, bracket, and Laurent coefficient independently.

For a periodic system use
\begin{equation}\label{eq:fourier}
\begin{aligned}
c_{k,a}&=L^{-1/2}\sum_R e^{-ik\cdot R}c_{R,a},\\
p_a(k)&=L^{-1/2}\sum_R e^{ik\cdot R}\sqrt2c_{R,a}^\dagger\Omega,\\
h_a(k)&=L^{-1/2}\sum_R e^{ik\cdot R}\sqrt2c_{R,a}\Omega.
\end{aligned}
\end{equation}
Thus $p_a(k)=\sqrt2c_{k,a}^\dagger\Omega$, whereas $h_a(k)=\sqrt2c_{-k,a}\Omega$. If $H_p(k)$ and $H_h(k)$ denote closed blocks in these \emph{same-phase} frames, then
\begin{equation}\label{eq:blochgreen}
G(z,k)=\tfrac12\bigl[(z-H_p(k))^{-1}
 +\{(z+H_h(-k))^{-1}\}^{T}\bigr].
\end{equation}
For nonclosed sectors replace each inverse by the compressed full inverse, retaining $-k$ and the transpose. Accordingly $B(k)=\{E_h(-k)^\dagger\mathcal H_h(-k)E_h(-k)\}^T$. Using instead a hole frame defined directly by $\sqrt2c_k\Omega$ removes the explicit $-k$, but changes the frame convention. Equation~\eqref{eq:blochgreen} uses the former throughout.

For the target, the real-space relation is $H_h=I-W^T$. In the same-phase Bloch frame it becomes $H_h(k)=I-W(-k)^T$, so $H_h(-k)^T=I-W(k)$. This gives Eq.~\eqref{eq:target}. Substitution of $H_h(k)^T$ without the $-k$ generally gives a different answer. The saved finite-torus Fourier test includes complex nonreal coefficients and checks this distinction at off-symmetry momenta.

\section{The higher-body comparator and its boundary}\label{app:target}
The onsite atom is the following quartic polynomial; annihilators are ordered as written:
\begin{equation}\label{eq:atom}
\begin{split}
7H_{\rm at}={}&8I-N+2c_0^\dagger c_1^\dagger c_0c_1
 +2c_2^\dagger c_3^\dagger c_2c_3\\
&-2\sum_{(a,b)\in\mathcal P}c_a^\dagger c_b^\dagger c_ac_b\\
&+4(c_0^\dagger c_1^\dagger c_2c_3+c_2^\dagger c_3^\dagger c_0c_1),
\end{split}
\end{equation}
where $\mathcal P=\{(0,2),(0,3),(1,2),(1,3)\}$. Its spectrum is $0$ on $g$, $1$ on the eight odd-charge states, and $8/7$ on the other seven even states. In particular $H_{\rm at}\ge I-\ket g\bra g$. This is exactly the Fidkowski--Kitaev atom~\cite[Sec.~II, Eq.~(8)]{fidkowski}, in the spectral normalization of You et al.~\cite[Eqs.~(2)--(3)]{you}. For $w>0$ let $H_{\rm You}$ be their single-site interaction, $\psi=(\ket0-\ket{\mathrm{full}})/\sqrt2$, and $U_{\rm ph}=x_2x_3$. Then
\begin{equation}\label{eq:atomequivalence}
U_{\rm ph}\psi=g,\qquad
H_{\rm at}=\frac{U_{\rm ph}(H_{\rm You}+14wI)U_{\rm ph}^\dagger}{14w}.
\end{equation}
This even canonical transformation sends $c_2,c_3$ to $-c_2^\dagger,-c_3^\dagger$ and fixes $c_0,c_1$; it is not number conserving in the original charge convention. The operator identification is the present source comparison, not a theorem stated in those papers. Section~\ref{supp:S1} proves it on the full sixteen-state space and describes an exact check of the original fourteen-term FK polynomial. The atom and its $8/7$ level are prior-art ingredients; the global charge-conserving restriction is a separate statement.

The complete sextic coefficient table in Section~\ref{supp:S3} defines directed operators $L_{ab}$ on two quartets with particle transfer $T_{ab}=1$ and reverse hole transfer $S_{ab}=-1$, zero ground action, and no leakage from the full ground/one-defect subspace. Their Hermitian phase-twisted combinations have norm one. Combining them with the Fourier coefficients of $W$ and the onsite $t\operatorname{diag}(1,-1,-1,1)$ field produces $H_p=I+W$ and $H_h=I-W^T$ in real space. A bond away from a defect annihilates its ground factors; an incident bond transfers the defect by its exact local action. Even spectator parity fixes the CAR embedding signs. This is the written closure-to-Green bridge, not a consequence of a formal gap statement alone.

The onsite field costs at most $2tQ_i$. Each directional bond has norm at most $2t$, and at most four incident contributions give
$H\ge(1-10t)\sum_iQ_i=\frac12\sum_iQ_i$ at $t=1/20$. Finite periodic graphs must resolve the range and distinct endpoints; aliases and self-bonds require separate treatment. The selected inherited formal graph proof covers these normalized hypotheses. Global electron frames, the Lehmann/Fourier assembly, and the topology calculation remain analytic. The broader local interaction-order hierarchy assumes prescribed forward and reverse actions and exact local closure; it is not a universal body-order minimum for Green topology.

% Mathematical supporting appendices integrated from the retained C157 source.
\onecolumn
\setcounter{section}{0}
\setcounter{equation}{0}
\setcounter{figure}{0}
\renewcommand{\thesection}{S\arabic{section}}
\renewcommand{\theequation}{S\arabic{equation}}
\renewcommand{\thefigure}{S\arabic{figure}}
\renewcommand{\theHsection}{support.\arabic{section}}
\renewcommand{\theHequation}{support.\arabic{equation}}
\renewcommand{\theHfigure}{support.\arabic{figure}}
\section*{Mathematical supporting appendices}
These appendices contain the atom correspondence, proof details for the variance, dressed response and dimer estimates, and the connected local Green-bundle construction. The ground is an exact product in the rigidity result and is dressed in the connected construction. Section~\ref{supp:connected} specifies the external gap theorem and gives the locality, summability, and bulk-limit arguments.

\section{Exact identification of the local atom}\label{supp:S1}
Use four canonical modes in order $0,1,2,3$, with $x_a=c_a+c_a^\dagger$, $y_a=-i(c_a-c_a^\dagger)$ and $\gamma=(x_0,y_0,x_1,y_1,x_2,y_2,x_3,y_3)$. Let $P_e$ be the even-parity projector and
\begin{equation}
\psi=\frac{\ket0-\ket{\mathrm{full}}}{\sqrt2},\qquad
 g=\frac{\ket{1100}+\ket{0011}}{\sqrt2}.
\end{equation}
Fidkowski--Kitaev give their fourteen-term interaction $W_{\rm FK}$ in Eq.~(8), with this Majorana pairing in Eqs.~(9)--(10)~\cite{fidkowski}. You et al. give the same onsite interaction and its complete spectral decomposition in Eqs.~(2)--(3)~\cite{you}:
\begin{equation}
H_{\rm You}=wW_{\rm FK}=-14wP_\psi+2w(P_e-P_\psi),\qquad w>0.
\end{equation}
The eight odd states have energy zero. Define $U_{\rm ph}=x_2x_3$. Direct CAR action gives
\begin{equation}
\begin{gathered}
U_{\rm ph}\psi=g,\quad U_{\rm ph}P_eU_{\rm ph}^\dagger=P_e,\\
U_{\rm ph}c_aU_{\rm ph}^\dagger=c_a\ (a=0,1),\qquad
U_{\rm ph}c_aU_{\rm ph}^\dagger=-c_a^\dagger\ (a=2,3).
\end{gathered}
\end{equation}
Thus the normalized atom is the exact full-operator identity
\begin{equation}\label{eq:atomid}
H_{\rm at}=\frac{U_{\rm ph}(H_{\rm You}+14wI)U_{\rm ph}^\dagger}{14w}
=I+\frac17P_e-\frac87P_g.
\end{equation}
It has eigenvalues $0,1,8/7$ with multiplicities $1,8,7$. Expanding the right side by CAR yields the normal polynomial displayed in the article, including the signs determined by its annihilator ordering. Hence $H_{\rm at}\ge I-P_g$.

The interaction and spectrum belong to the cited sources. Equation~\eqref{eq:atomid} is the equation-level identification made in the present comparison, first recognized during the pass04 critique, not an assertion that FK or You states the present global U(1)-conserving kernel theorem. The map is even and canonical but not number conserving: it changes $N$ to $n_0+n_1+2-n_2-n_3$. He et al. independently display the charge-two quartet up to an onsite phase and its half-filled density in Sec.~II D, Eq.~(7) and following correlators~\cite{he}.

A separate exact-arithmetic calculation checks this identity using the literal fourteen FK terms and the manuscript polynomial as exact $16\times16$ matrices. It checks the spectral-projector equality, unitary and state maps, mode transformations, spectrum, parity preservation, and failure of number conservation. The finite formal checks in Section~\ref{supp:S8} have their own stated scope.

\section{Continuous and finite radii and the uniform scalar limitation}\label{supp:S2}
\subsection*{The continuous radius does not transfer unchanged to finite tori}
Let $d(k)=(\sin k_x,\sin k_y,-1+\cos k_x+\cos k_y)$ and $W=t[(-d\cdot\sigma)\oplus(-\sigma_z)]$. On the continuous torus, the two points $(0,0),(\pi,\pi)$ give radius at least $2t$, attained by the article's constant center. On the $3\times3$ grid, $\pi$ is absent and the exact radius is instead $7t/4$.

To prove this for arbitrary Hermitian centers, compress to the active block. Write a compressed center as $aI+b\cdot\sigma$. Its distance to a traceless target $d\cdot\sigma$ is $|a|+|b-d|$, so $a=0$ cannot worsen it. Reflections $k_x\mapsto-k_x$ and $k_y\mapsto-k_y$ allow averaging $b_x,b_y$ to zero without increasing the maximum. Equivalently, the mean squared distance to the four corner vectors already bounds the radius for any horizontal center. With $b=(0,0,z)$ the relevant squared distances are
\begin{equation}
(1-z)^2,\qquad \frac34+\left(-\frac12-z\right)^2,\qquad
\frac32+(-2-z)^2.
\end{equation}
The maximum of the first and third is minimized at their intersection $z=-3/4$, with value $49/16$. For $z<-3/4$ the first is larger; for $z>-3/4$ the third is larger. The middle value is then $13/16$. Therefore the radius of $d\cdot\sigma$ is exactly $7/4$. For $-td\cdot\sigma$ the center is $3t\sigma_z/4$. Matching the spectator block attains the full four-band radius; active compression supplies the lower bound even for off-block centers. At $t=1/20$ the result is $7/80=0.0875$.

The separate variance-density statement is unchanged. On resolved periods at least three, four directed Fourier coefficients have Frobenius norm $t$, so the ordered-pair variance bound gives $t^2$ per cell. A finite grid is not a continuous bundle, and no finite-grid Chern theorem is inferred from this radius.

\subsection*{A uniform scalar centered field is sign definite}
For a quartic exact-product ground, write $H=eI+H_4+\kappa(N-2q)$. The antiunitary fixes the product and the even part $eI+H_4$, and maps particles to holes. In common particle coordinates let $Q$ be the restriction of $eI+H_4-E_0$. The full charged operators are identified with $Q+\kappa I$ and $Q-\kappa I$, including their complementary states. Strict charged positivity implies $Q>|\kappa|I$. The correctly transposed electron-coordinate hole term gives
\begin{equation}
\begin{split}
G(0)&=\frac12E_p^\dagger\bigl[(Q-\kappa I)^{-1}-(Q+\kappa I)^{-1}\bigr]E_p\\
&=\kappa E_p^\dagger(Q^2-\kappa^2I)^{-1}E_p.
\end{split}
\end{equation}
An isometric compression of a positive definite matrix is positive definite. This proves the asserted sign for nonzero $\kappa$ and zero for $\kappa=0$, without bright-space invariance. The positive bundle of a continuous family is the full fixed electron space or the zero space. This obstruction covers only a uniform scalar $K=\kappa I$ on all modes. Nonuniform quartet scalar fields and general flavor-dependent onsite stabilizers remain outside it.

\section{The sextic comparator and exact transfer data}\label{supp:S3}
The rational transfer seed and signed permutations below specify the earlier sextic comparator used in the article.

For increasing lists $C,A$, let $M(C,A)=\prod_{i\in C}c_i^\dagger\prod_{j\in A}c_j$, preserving the displayed order. A row $(v,C_A,A_A,C_B,A_B)$ specifies $v M_A(C_A,A_A)^\dagger M_B(C_B,A_B)$. Site A precedes B in global CAR order; the adjoint reverses operator order and its signs must be retained. The exact seed $L_{00}$ is:
\begin{center}\small
\begin{tabular}{rllll}\toprule
$4v$ & $C_A$ & $A_A$ & $C_B$ & $A_B$\\\midrule
-2 & $[]$ & $[0]$ & $[]$ & $[0]$\\
-3 & $[]$ & $[0]$ & $[1]$ & $[2,3]$\\
-5 & $[]$ & $[0]$ & $[0,1]$ & $[0,2,3]$\\
2 & $[]$ & $[0]$ & $[1,3]$ & $[0,1,3]$\\
2 & $[1]$ & $[0,1]$ & $[1]$ & $[0,1]$\\
1 & $[1]$ & $[0,1]$ & $[1]$ & $[2,3]$\\
-3 & $[1]$ & $[2,3]$ & $[]$ & $[0]$\\
1 & $[1]$ & $[2,3]$ & $[1]$ & $[0,1]$\\
-1 & $[1]$ & $[2,3]$ & $[2]$ & $[0,2]$\\
-1 & $[1]$ & $[2,3]$ & $[3]$ & $[0,3]$\\
-1 & $[2]$ & $[0,2]$ & $[1]$ & $[2,3]$\\
2 & $[2]$ & $[0,2]$ & $[3]$ & $[0,3]$\\
-1 & $[3]$ & $[0,3]$ & $[1]$ & $[2,3]$\\
-5 & $[0,1]$ & $[0,2,3]$ & $[]$ & $[0]$\\
2 & $[1,2]$ & $[0,1,2]$ & $[]$ & $[0]$\\\bottomrule
\end{tabular}\end{center}
The signed Gaussian transformations $c_i^\dagger\mapsto s_i c_{\pi(i)}^\dagger$ preserving $g$ and carrying particle and hole channel 0 to channel $a$ are
\begin{center}\small
\begin{tabular}{rll}\toprule
$a$ & $\pi$ & $s$\\\midrule
$0$ & $[0,1,2,3]$ & $[1,1,-1,-1]$\\
$1$ & $[1,0,2,3]$ & $[1,-1,-1,-1]$\\
$2$ & $[2,3,0,1]$ & $[1,1,-1,-1]$\\
$3$ & $[3,2,0,1]$ & $[1,-1,-1,-1]$\\\bottomrule
\end{tabular}\end{center}
Conjugating by these transformations separately on sites A and B generates all sixteen $L_{ab}$. The sign of a creation string includes the sign from restoring increasing order. Each operator has forward particle transfer $T_{ab}=1$, reverse hole transfer $S_{ab}=-1$, zero action on the product, and exact local closure. The Hermitian phase-twisted combination has norm one. The earlier restricted degree-four obstruction and degree-eight independent-transfer construction assume prescribed exact forward and reverse actions and local closure. Those claims concern the direct-bond hierarchy under its stated hypotheses.

Assemble the Fourier coefficients of $W$ with the onsite field $t\operatorname{diag}(1,-1,-1,1)$. An off-defect bond annihilates the local product; an incident bond applies the exact transfer. Even spectator parity gives the global CAR signs. Consequently $H_p=I+W$ and $H_h=I-W^T$ in real space. For same-phase Bloch frames the hole block is $H_h(k)=I-W(-k)^T$ and the electron Green function uses $H_h(-k)^T$. This yields the article's target exactly. Replacing the transpose by an adjoint at complex frequency or dropping $-k$ changes the convention and generally the result.

The finite-graph lower bound is $H\ge(1-10t)\sum_iQ_i=\tfrac12\sum_iQ_i$ at $t=1/20$. Its hypotheses are distinct ordered endpoints, source X/Y coefficient normalization, unit twists, optional adjoint orientation, and no more than four incident contributions counted with multiplicity. Aliased bonds and self-bonds are not automatically covered. This bound is for the sextic comparator; it supplies no gap for a hypothetical quartic topological successor.

\section{Complete physical three-quartet regression}\label{supp:S4}
This is a finite twelve-mode quartic Hamiltonian, with no projected carrier. Put $Z_i=N_i-2$, $\lambda=1/100$, and
\begin{equation}
J_{ij}^{ab}(u)=u c_{ia}^\dagger c_{jb}+\bar u c_{jb}^\dagger c_{ia},\qquad
F_i=n_{i0}+n_{i1}-1.
\end{equation}
The full Hamiltonian is
\begin{equation}
\begin{split}
H={}&\sum_{i=0}^2H_{{\rm at},i}
+\lambda\!\sum_{(i,j,a,b,u)\in\mathcal B}(Z_i+Z_j)J_{ij}^{ab}(u)
+\lambda(F_0Z_1+F_1Z_2)\\
&+i\lambda(n_{00}-n_{01})(c_{11}^\dagger c_{22}-c_{22}^\dagger c_{11})
+\sum_{i=0}^2t_i(n_{i0}-n_{i1}-n_{i2}+n_{i3}),\\
\mathcal B={}&\{(0,1,0,2,(3+4i)/5),(1,2,1,3,(4-3i)/5),(0,2,3,0,i)\},\quad
(t_0,t_1,t_2)=(2,3,1)/100.
\end{split}
\end{equation}
The symbol $i$ in complex coefficients is the imaginary unit, whereas the subscript $i$ labels a quartet. All monomials have physical degree at most four after CAR reduction. In each charge-assisted term $Z_i+Z_j$ commutes with its hopping. Every displayed support perturbation annihilates the product on that support.

Each of the three hopping terms has norm at most $3\lambda$; each density term at most $2\lambda$; the three-quartet term at most $\lambda$; each onsite field at most $2t_i$. For any such Hermitian support term $V_S$, with $Q_i=I-P_{g_i}$,
\begin{equation}
V_S\ge-\norm{V_S}\left(I-\prod_{i\in S}(I-Q_i)\right)
\ge-\norm{V_S}\sum_{i\in S}Q_i.
\end{equation}
Summing gives site budgets $(13,17,11)/100$, hence $H\ge(83/100)\sum_iQ_i\ge(83/100)(I-P_\Omega)$. This analytic all-sector bound and the exact zero ground establish uniqueness and a gap. No large-size limit or 2D topology is asserted.

A finite calculation uses all $4096$ states by charge and both complete $792$-dimensional charged sectors, all twelve electron channels, full Lehmann residues, the centered moment, leakage, and the Schur comparison. Removing onsite odd fields gives $G(0)=0$. The complex wrong-transpose control distinguishes the two conventions. The analytic gap follows from the support budgets above.

\section{Supporting figures and the abstract matrix witness}\label{supp:S5}
\begin{figure}[htbp]\centering
\includegraphics[width=0.55\textwidth]{rigidity.pdf}
\caption{Optional schematic for the article's global proof. The total Hamiltonian is split by Majorana degree and local charge patterns; no per-term preservation or exact closure is assumed. The constrained coefficient is centered, not bare hopping.}
\end{figure}
Let $h_d(k)=d(k)\cdot\sigma$, $0<\lambda<1$, and consider positive matrix families in a common electron frame:
\begin{equation}
\mathcal H_p=\begin{pmatrix}4I&R_p\\R_p&4I\end{pmatrix},\quad
\mathcal H_{h,\mathrm{el}}=\begin{pmatrix}4I&R_h\\R_h&4I\end{pmatrix},\quad
R_{p,h}=\lambda(I\pm h_d/2).
\end{equation}
Both compressions equal $4I$, so their first moment is zero. The full gap is at least $4-5\lambda/2$ and the uniform leakage norm is $5\lambda/2$. Their Schur complements are
\begin{equation}
S_{p,h}=4I-\frac{\lambda^2}{4}(I\pm h_d/2)^2,\qquad S_p-S_h=-\frac{\lambda^2}{2}h_d.
\end{equation}
For an eigenvalue $x$ of $h_d$, the Green eigenvalue is $-\lambda^2x/[4S_p(x)S_h(x)]$. It has the opposite sign to $x$ and magnitude at least $\lambda^2/64$. With the article's orientation its positive bundle has Chern number $-1$. The minimum occurs at $|x|=1$, giving the exact gap
\begin{equation}
g_{\rm abs}(\lambda)=\frac{\lambda^2}{4(4-9\lambda^2/16)(4-\lambda^2/16)}.
\end{equation}
The denominator decreases and the numerator magnitude increases as $|x|$ increases over $[1,3]$. Thus the scaling is genuinely quadratic in the relaxed positive-sector class. The physical quartic zero-moment proposition forbids realization of these matrices in the exact quartet-product scaffold. Neither a physical model nor optimality of the Schur coefficient follows.
\begin{figure}[htbp]\centering
\includegraphics[width=0.55\textwidth]{abstract_scaling.pdf}
\caption{Abstract positive-sector gap and its quadratic asymptote, with the full-gap Schur ceiling. This is an exponent check in the relaxed matrix class. It is not physically realizable in the stated quartic zero-moment scaffold.}
\end{figure}

\section{Scope and evidence by result}\label{supp:S6}
The global rigidity and variance arguments are analytic. The exact local atom comparison is in Section~\ref{supp:S1}. Section~\ref{supp:S2} treats the finite and continuous radii separately. The exact sextic transfer coefficients and the finite-graph bound are in Section~\ref{supp:S3}. The twelve-mode calculation in Section~\ref{supp:S4} checks a finite physical quartic model. Section~\ref{supp:S5} gives a positive-sector matrix witness in the relaxed setting. The response, dimer bounds, and connected construction are proved in Sections~\ref{supp:response}, \ref{supp:dimer}, and \ref{supp:connected}, respectively, under the hypotheses stated there. The finite computations check signs and implementations.

\section{Inherited finite-graph scope and scientific lineage}\label{supp:S7}
The earlier direct-bond work includes proofs of the local atom identity, the normalized sextic directional bounds, and the finite-graph gap and product-ground statements for the actual CAR Hamiltonian. Its graph hypotheses are ordered distinct endpoints, normalized X/Y coefficients at $t=1/20$, unit twists, optional reverse orientation, and at most four incident contributions counted with multiplicity. The inherited formal checks cover that exact scope. The historical exact-spectrum circuit, the dispersive sextic comparator, and the global centered-moment obstruction concern distinct constructions or hypotheses. The bulk and topological steps in the present paper use the separate written arguments.

\section{Scope of local finite formal checks}\label{supp:S8}
The local finite checks cover explicit four-mode occupation CAR and the centered quartet action. They also cover antiunitary separation assuming an even residual, the integer-cleared finite-matrix FK atom identification, finite transpose and scalar-resolvent identities, and the finite-radius calculation for Euclidean centers. The bridges to the physical operators, lattices and all-volume statements are given by the written arguments.

\section{Exact variance decomposition and equality}\label{supp:variance}
Let $H=eI+H_2+H_4$ be the unique expansion by distinct-Majorana degree, with the physical hypotheses of the article but without an eigenstate assumption. The quartet product has vanishing expectation for every centered quadratic, so
\begin{equation}
u=H_2\Omega,\qquad v=(H_4-\langle H_4\rangle_\Omega)\Omega,
\qquad (H-\langle H\rangle_\Omega)\Omega=u+v.
\end{equation}
The global conjugate-linear isometry obeys $\mathcal C\Omega=\Omega$, $\mathcal Cu=-u$, and $\mathcal Cv=v$. Therefore
\begin{equation}
\langle u,v\rangle=-\overline{\langle u,v\rangle},\qquad
\|u+v\|^2=\|u\|^2+\|v\|^2.
\end{equation}
This is real orthogonality. It does not assert that the complex inner product is zero.

Write $H_2=c^\dagger Kc-\operatorname{tr}K/2$ and
$h_{2,i}=c_i^\dagger K_{ii}c_i-\operatorname{tr}K_{ii}/2$.
For every ordered pair $i\ne j$, the vectors $2c_{ia}^\dagger c_{jb}\Omega$ are orthonormal over the sixteen flavor channels. Vectors belonging to different ordered pairs have different local charges. Onsite residuals preserve every quartet charge; each $h_{2,i}g_i$ has zero overlap with $g_i$ because its expectation is zero. Onsite residuals at different sites are therefore orthogonal, and all are orthogonal to the transfer states. It follows that
\begin{equation}
\|H_2\Omega\|^2=\frac14\sum_{i\ne j}\|K_{ij}\|_F^2
+\sum_i\|h_{2,i}g_i\|^2.
\end{equation}
Combining these identities proves the exact decomposition in the article. Equality in its ordered-pair variance inequality holds if and only if every onsite residual vanishes and $v=0$. The latter condition means that $\Omega$ is an eigenstate of $H_4$, not of an arbitrarily selected list of written quartic normal monomials. The first-moment identification is an algebraic commutator identity for the reference product; it becomes a ground-state Lehmann moment only under the separate ground-state assumption.

\section{Complete first response and its conventions}\label{supp:response}
For a finite simple graph of maximum degree $d_{\max}\ge1$, with each edge counted once, set
\begin{equation}
H_J=\sum_iH_{{\rm at},i}+J\sum_{\langle ij\rangle}Z_iZ_j,
\quad Z_i=N_i-2,\qquad
V=\sum_{\langle ij\rangle}(c_i^\dagger T_{ij}c_j+\mathrm{h.c.}).
\end{equation}
The charge interaction commutes with every atomic term and annihilates the product. On joint local charge eigenspaces, $|Z_i|\le2Q_i$ and
$|Z_iZ_j|\le2(Q_i+Q_j)$, where $Q_i=I-|g_i\rangle\langle g_i|$. Summing once per edge proves
\begin{equation}
H_J\ge(1-2d_{\max}|J|)\sum_iQ_i.
\end{equation}
For $|J|<1/(2d_{\max})$, this is an all-sector bound with a unique zero ground. It is independent of the earlier sextic model. A single bright electron or hole has energy one. Every component of $V\Omega$ has one charge $+1$ and one charge $-1$ on the endpoints of one edge, hence energy $2-J$. Other edges see a zero-charge endpoint. Thus first-order nondegenerate perturbation theory, with $\langle\Omega,\psi'(0)\rangle=0$, gives
\begin{equation}
E'(0)=0,\qquad \psi'(0)=-(2-J)^{-1}V\Omega.
\end{equation}
These are finite-volume derivatives. Let
\begin{equation}\label{eq:sresponsedomain}
\mathcal D_J=\{z\in\mathbb C:z\in\rho(\mathcal H_p(0)),\ -z\in\rho(\mathcal H_h(0))\}.
\end{equation}
The positive full charged gaps imply $i\mathbb R\subset\mathcal D_J$. For every fixed $z\in\mathcal D_J$, both complete inverses and the ground branch remain analytic for sufficiently small $t$, so the following differentiations are valid. No uniform connected-volume analytic radius is asserted.

\subsection*{Resolvent and source contributions}
Let $a,b$ be distinct-quartet electron indices and let $\mathsf T_{ab}$ be the corresponding entry of the full Hermitian hopping matrix. The CAR and the product density $I/2$ give
\begin{equation}
\begin{aligned}
\langle\Omega,c_aVc_b^\dagger\Omega\rangle&=\tfrac14\mathsf T_{ab},&
\langle\Omega,c_b^\dagger Vc_a\Omega\rangle&=-\tfrac14\mathsf T_{ab},\\
\left.\frac{d}{dt}\langle c_b^\dagger c_a\rangle_{\psi(t)}\right|_{t=0}
&=-\frac{\mathsf T_{ab}}{2(2-J)}.
\end{aligned}
\end{equation}
The overlaps vanish for nonedges and for an onsite pair when only $V$ is perturbed. The particle inverse contributes $+(z-1)^{-2}\mathsf T_{ab}/4$. In the hole term, differentiating $(z+H-E)^{-1}$ introduces a minus; its overlap has the opposite sign, so the contribution in electron coordinates is $+(z+1)^{-2}\mathsf T_{ab}/4$. The electron-coordinate transpose is required for arbitrary complex links. It transposes a matrix and does not conjugate $z$.

Changing the ground at both ends of the Lehmann matrix changes the particle and hole source weights by opposite amounts. Their combined contribution is
$[(z-1)^{-1}-(z+1)^{-1}]\mathsf T_{ab}/[2(2-J)]$.
Consequently, on $\mathcal D_J$, the full matrix derivative is
\begin{equation}
G'(z;0)=F_J(z)\mathsf T,\qquad
F_J(z)=\frac14\left[\frac1{(z-1)^2}+\frac1{(z+1)^2}\right]
+\frac1{2(2-J)}\left[\frac1{z-1}-\frac1{z+1}\right]
=\frac{(4-J)z^2-J}{2(2-J)(z^2-1)^2}.
\end{equation}
The displayed rational function is a meromorphic continuation of the derivative from $\mathcal D_J$, with possible poles only at $\pm1$. It is not a pointwise derivative assertion at dark real eigenvalues of either complete charged operator. Here at $J=0$, $F_0(z)=z^2/(z^2-1)^2$, so the static derivative is zero. Freezing the ground or freezing the charged resolvent instead gives nonzero terms of equal magnitude and opposite sign. The cancellation is for this full number-conserving canonical-electron problem; it is not an assertion that a different Majorana model's separate symmetry argument fails.

For a traceless Hermitian onsite matrix $A$ with $c_i^\dagger Ac_i g_i=0$, the ground does not change at first order under $\sum_i c_i^\dagger Ac_i$. The particle and electron-coordinate hole shifts are $A$ and $-A$, respectively. On $\mathcal D_J$, the added derivative is therefore
\begin{equation}
\frac12\left[(z-1)^{-2}+(z+1)^{-2}\right]A
=\frac{z^2+1}{(z^2-1)^2}A.
\end{equation}
Its static value is $A$.

\subsection*{Chemical potential and oddness}
Fix a chemical potential $\mu$ for which the same charge-$2q$ ground is selected and charged gaps remain positive for all sufficiently small couplings on the selected branch. Replacing $H$ by $H-\mu(N-2q)$ replaces $z$ by $z+\mu$ in both the preceding response and its domain condition: $z+\mu\in\mathcal D_J$. Meromorphic continuation remains separate from the physical derivative. The neutral particle-hole pair still costs $2-J$. Thus pure hopping has static derivative
\begin{equation}
G'(0;0)=\frac{\mu^2}{(\mu^2-1)^2}\mathsf T\qquad(J=0),
\end{equation}
which need not vanish. Chemical potential is not readjusted between the compared models.

At $\mu=0$, $\mathcal CH_J\mathcal C^{-1}=H_J$ and
$\mathcal CV\mathcal C^{-1}=-V$. The same holds for any added centered onsite quadratic. The unique ground at $t$ is carried, up to phase, to that at $-t$. Charge conjugation exchanges the complete particle and hole sectors. At zero frequency their compressed inverses are Hermitian, and the required transpose in electron coordinates gives
\begin{equation}
G(0;-t)=-G(0;t).
\end{equation}
Every even Taylor coefficient vanishes. This identity concerns the entire canonical-electron matrix, not just its trace, and is used only within a unique-ground analytic branch. At nonzero $\mu$, charge conjugation changes the chemical potential as well, so the fixed-$\mu$ oddness assertion cannot be imported unchanged.

\subsection*{Why the full-resolvent domain is necessary}
A two-atom control uses $J=-1/32$, $T=E_{00}$, and no onsite field. A dark particle eigenvalue at $z_0=247/112$ acquires source weight and moves under hopping. For electron mode 1 on atom A, use the charged occupation-mask basis $(47,62,206)$, with modes $0$--$3$ on A and $4$--$7$ on B. The invariant block before ground-energy subtraction and its source are
\begin{equation}
H_p^{\rm raw}(t)=\begin{pmatrix}247/112&-t&0\\-t&11/7&-4/7\\0&-4/7&11/7\end{pmatrix},\qquad
p(t)=\begin{pmatrix}0\\1/2\\1/2\end{pmatrix}
+t\begin{pmatrix}16/65\\0\\0\end{pmatrix}+O(t^2).
\end{equation}
Here $E(t)=-(16/65)t^2+O(t^3)$. Eliminating the lower block at $z_0$ gives $b=56/135$, $r=1136/135$ and $q=16/65-b$. The source-weight/resolvent ratio has the nonzero limit
\begin{equation}
\lim_{t\to0}[G_{11}(z_0;t)-a(z_0)]
=\frac{q^2}{-16/65-r}=-\frac{2738}{833625}.
\end{equation}
Thus filling in the removable base pole does not restore continuity, although the rational $F_J(z_0)$ is regular. The exact finite CAR/block calculation checks this domain distinction. The imaginary-axis and static results retain their stated domains.

\section{Dressed dimer gap and full Green remainder}\label{supp:dimer}
Consider one pair of quartets with
\begin{equation}
H_d(t)=H_{{\rm at},A}+H_{{\rm at},B}+JZ_AZ_B+tV_d,
\quad V_d=c_A^\dagger Tc_B+c_B^\dagger T^\dagger c_A,
\quad |J|\le\tfrac14.
\end{equation}
Let $B=\|V_d\|=\|T\|_1$, the sum of the singular values of $T$. To verify the equality, diagonalize $T$ by independent unitary rotations on the two four-mode spaces. The one-body hopping eigenvalues are $\pm s_a$, and the Fock eigenvalues are sums of occupied one-body eigenvalues; their maximum absolute value is $\sum_a s_a$. The constant case $B=0$ is immediate and is excluded only when a reciprocal of $B$ is written.

The base ground is $\Omega_d=g_Ag_B$ and is unique. On one excited atom the energy is at least one and the charge product vanishes. On two excited atoms the energy is at least $2-4|J|\ge1$. Since the base terms commute, these joint-eigenspace estimates give an all-sector gap at least one. For real $t$, Weyl's inequality yields
\begin{equation}
\Delta_d(t)\ge1-2B|t|.
\end{equation}
For $|t|<1/(2B)$ the lowest eigenvalue stays simple and cannot leave charge four. Moreover,
\begin{equation}
\|V_d\Omega_d\|^2=\tfrac12\|T\|_F^2,
\qquad \psi'_d(0)=-\frac{V_d\Omega_d}{2-J}.
\end{equation}
Every nonzero link therefore gives genuine dressing of the original quartet product.

\subsection*{A holomorphic full-electron bound}
Complexify the parameter to $w$ and choose $r=1/(4B)$. On the circle $|\zeta|=1/2$ the unperturbed resolvent has norm at most two. For $|w|\le r$ the Neumann series gives
\begin{equation}
\|[\zeta-H_d(0)-wV_d]^{-1}\|\le4.
\end{equation}
The corresponding Riesz projection $P(w)$ is analytic, has rank one, and obeys $\|P(w)\|\le2$. Its enclosed eigenvalue $E(w)$ is analytic and satisfies $|E(w)|\le B|w|$: the spectrum of a bounded perturbation of the normal base operator lies within $B|w|$ of the base spectrum, and this isolated branch lies in the disc about zero. This also shows that it remains in the charge-four subspace.

At $z=i\omega$, $\omega\in\mathbb R$, each unperturbed charged resolvent has norm at most $(1+\omega^2)^{-1/2}\le1$. In either complete charged sector the change in the generator $H_d(w)-E(w)$ has norm at most $2B|w|\le1/2$. Both full charged resolvents consequently have norm at most two, uniformly in $\omega$ and $w$ on the disc.

Define the holomorphic Green matrix by traces with $P(w)$ and these complete charged resolvents. This is the analytic continuation of the physical matrix on real $w$; it avoids conjugating a holomorphic eigenvector. For unit electron coefficient vectors $u,v$, the CAR implies $\|c(u)\|,\|c(v)\|\le1$. A rank-one idempotent has trace norm equal to its operator norm, including when it is not orthogonal. Each particle or hole trace is therefore bounded by four, giving
\begin{equation}
\|G_d(i\omega;w)\|\le8.
\end{equation}
Cauchy's estimate bounds the matrix Taylor coefficients by
$\|G_n(i\omega)\|\le8r^{-n}$. The first two are
\begin{equation}
G_0(z)=\frac{z}{z^2-1}I_8,
\qquad G_1(z)=F_J(z)\mathsf T_d,
\qquad \mathsf T_d=\begin{pmatrix}0&T\\T^\dagger&0\end{pmatrix}.
\end{equation}
For real $x=4B|t|<1$, summing all coefficients from $n=2$ gives
\begin{equation}
\sup_{\omega\in\mathbb R}\left\|G_d(i\omega;t)-\frac{i\omega}{(i\omega)^2-1}I_8
-tF_J(i\omega)\mathsf T_d\right\|\le\frac{8x^2}{1-x}.
\end{equation}
At zero frequency, the oddness established in Section~\ref{supp:response} removes every even coefficient. Since $c_J=-J/[2(2-J)]$,
\begin{equation}
\|G_d(0;t)-tc_J\mathsf T_d\|\le\frac{8x^3}{1-x^2}.
\end{equation}
For $|t|\le1/(8B)$, the right sides are bounded by $256B^2t^2$ and $(2048/3)B^3|t|^3$, respectively, and the gap is at least $3/4$. The constants are conservative. The imaginary axis remains uniformly separated from charged poles throughout; evaluating at zero and differentiating in $t$ commute in this controlled domain.

\subsection*{Many dimers and the topology boundary}
For disjoint identical dimers, the many-body ground is the tensor product of their dressed charge-four grounds. Its all-sector gap is the one-dimer gap, independently of the number of dimers. In the infinite product representation the same bound holds for the excitation gap above the product ground. A source electron on one dimer cannot be removed on another because each dimer charge is conserved. The full Green matrix is therefore a direct sum of the eight-electron blocks. Its norm is the supremum of the block norms, proving that both remainder bounds are genuinely volume-uniform.

With one dimer as the periodic unit cell, the Green matrix has no momentum dependence. Its positive bundle, when nonsingular, is constant. Assigning a dimer across a chosen unit-cell boundary only changes the globally defined periodic orbital frame; it does not create a Chern class. Repeating this model in two spatial dimensions does not make it a connected topological realization.

\section{A nonlocal exact control}\label{supp:boundary}
The product partition matters independently of physical CAR degree. In a finite periodic volume, take four canonical Fourier modes $c_{k,a}$ at each $k$ and set
\begin{equation}
H_{\rm nl}=\sum_k\left[H_{\rm at}(c_k)+c_k^\dagger W(k)c_k\right],
\qquad W(k)=t h(k),
\end{equation}
with the article's four-band symbol $h=(-d\cdot\sigma)\oplus(-\sigma_z)$. The ground factors are momentum quartets $g_k$, not the physical real-space quartets. Each traceless active two-band field and the spectator field stabilize $g_k$. The quadratic Fock norm is at most $4|t|$, since the one-body eigenvalues are $\pm|d|t,\pm t$ and $1\le|d|\le3$. Thus
\begin{equation}
H_{{\rm at},k}+c_k^\dagger W(k)c_k\ge(1-4|t|)Q_k.
\end{equation}
For $|t|<1/4$, this gives a unique many-body ground and gap at least $1-4|t|$, including a bound $4/5$ at $t=1/20$. The particle block is $I+W(k)$ and the hole block is $I-W(k)^T$ in common electron coordinates, so the full four-electron Green function equals the article's dispersive comparator.

This Hamiltonian is quartic in real-space CAR generators, but its interaction is long-ranged: an atom local in momentum is not local in real space. It neither preserves the real-space quartet product nor provides weak finite-range dressing of that product. The global rigidity theorem applies to its momentum-quartet partition, where its first moment is onsite. This control does not contradict that theorem or solve the local connected problem.

The finite-range connected construction is proved separately in Section~\ref{supp:connected}. Its selected coupling is $J=-1/32$, with positive response coefficient $1/130$; the positive-$J$ dimer examples in Section~\ref{supp:verification} are distinct regression controls.

\section{Current formal and finite verification scope}\label{supp:verification}
The finite formal checks cover the abstract conjugation norm decomposition, a finite Gram-projection inequality and its equality conditions, and supplied rational response and scalar remainder identities. The physical CAR and Gram identifications, the Lehmann differentiation, and the final cubic matrix bound use the written arguments. The formal checks do not include the infinite-volume limit or the topological proof.

\subsection*{Independent finite calculations}
Independent integer-matrix calculations check the nine perturbation norm bounds and support-ground annihilation for the twelve-mode model in Section~\ref{supp:S4}, including arbitrary spectator states. The support-projector argument gives the analytic gap bound.

New independent two-quartet calculations use all 256 Fock states, the 70-dimensional charge-four ground sector, both complete 56-dimensional charged sectors, all eight canonical electrons, and the actual dressed ground energy. Exact rational complex overlaps verify the response at $J=0,1/32,1/8$, giving static hopping coefficients $0,-1/126,-1/30$. Real single-channel, all-flavor, and general complex links are included. Symmetric finite-step derivatives, with optional allowed onsite stabilizers, agree with the complete formula at the tested frequencies. The observed pure-hopping cubic coefficients are numerical diagnostics, not exact new coefficients claimed here.

At fixed $\mu=1/10$, independent full-Fock calculations verify the frequency shift while preserving the same neutral ground. The response formula gives coefficients $100/9801$ at $J=0$ and $50/22869$ at $J=1/32$; the numerical derivative checks are separate from these rational substitutions. Thirty-six finite dimers at $J=-1/4,0,1/32,1/4$, three links, and three allowed couplings pass the independent gap and conservative-remainder comparisons, including 216 sampled imaginary frequencies. Samples do not prove the all-frequency or arbitrary-volume estimates in Section~\ref{supp:dimer}.

The resolvent calculations use a generic linear solve with its residual checked. Focused final-model checks use $J=-1/32$, $\alpha=1/130$, the actual $T_x,T_y$ and a general complex link, together with onsite $\alpha h_0$ on both atoms. Exact rational full $8\times8$ overlap identities pass. Symmetric derivative errors at step $10^{-4}$ are about $1.31\times10^{-10}$ for the specified links and $1.17\times10^{-8}$ for the general link; static error halving ratios are approximately eight. These dimer gap checks include the onsite perturbation in $B$, with $B\le67/65$ for $T_x,T_y$. Symbol-only grids give Chern $-1$ and are not interacting-lattice verification. The connected construction in Section~\ref{supp:connected} is established by its analytic argument and cited gap input, not by these finite tests.

\section{Connected finite-range quartic construction}\label{supp:connected}
This section proves the connected existence result using Teufel's product-ground gap theorem~\cite[Theorem~3.9(a)]{teufel} as an external mathematical input. The preprint is recent, and its gap-stability proof is neither independently reproduced here nor Lean certified. The proof chain is: all-sector gap and spectral flow; complete filtered resolvent; summable coupling derivatives; torus-to-bulk limit; invertible Chern homotopy. Finite tests and formal algebra in Section~\ref{supp:verification} are separate evidence. The finite-range regularity argument below is separate from that input. It supplies the complete-electron remainder needed for a Bloch-bundle conclusion, rather than substituting a finite-volume derivative or a projected carrier model.

\subsection*{Specified model and local bounds}
At each square-lattice site use four canonical modes, $Z_x=N_x-2$, the charge-two state $g_x$, and $Q_x=I-|g_x\rangle\langle g_x|$. The atom is the ordinary degree-four polynomial identified in Section~\ref{supp:S1}, even though its spectral representation uses projectors. Set
\begin{equation}\label{eq:sconnectedmodel}
\begin{aligned}
J&=-\tfrac1{32},\quad \alpha=\tfrac1{130},\quad h_0=\operatorname{diag}(1,-1,-1,1),\\
T_x&=\tfrac12(-\sigma_z+i\sigma_x)\oplus0_2,\qquad
T_y=\tfrac12(-\sigma_z+i\sigma_y)\oplus0_2,\\
H_J&=\sum_xH_{{\rm at},x}+J\sum_{\langle xy\rangle}Z_xZ_y,\\
V&=\sum_{x,\nu=x,y}(c_x^\dagger T_\nu c_{x+e_\nu}+\mathrm{h.c.})
+\alpha\sum_xc_x^\dagger h_0c_x,\qquad H(t)=H_J+tV.
\end{aligned}
\end{equation}
The Fourier convention is $c_x=|\Lambda|^{-1/2}\sum_ke^{ik\cdot x}c_k$. These links give the stated $h_{\rm off}$ and $h=h_0+h_{\rm off}=(-d\cdot\sigma)\oplus(-\sigma_z)$. The onsite field annihilates both occupied pairs in $g$. All terms are even, self-adjoint after adding their conjugates, number conserving, finite range, and of physical degree at most four.

Commutativity of the reference terms gives the two-sided defect-count form bounds
\begin{equation}\label{eq:scoercivity}
\tfrac34\sum_xQ_x\le H_J\le\left(\tfrac87+\tfrac14\right)\sum_xQ_x.
\end{equation}
They hold first on finite graphs and finite-defect vectors in the product representation. Closing the forms identifies the reference GNS form domain with that of the defect count; finite-defect vectors are a form core. This checks excitation-number coercivity, not merely a charged gap.

For an interaction $\Phi$, use the rooted norm
\begin{equation}
\|\Phi\|_{1,1;2}=\sup_x\sum_{X\ni x}|X|^2e^{\operatorname{diam}X}\|\Phi(X)\|.
\end{equation}
Both $T_\nu$ have singular values $(1,0,0,0)$, so each Hermitian hopping bond has Fock norm one. Each density bond has norm $4|J|$, and the onsite field has norm $2\alpha$. Four bonds meet each site. Consequently
\begin{equation}\label{eq:snorms}
\|\Phi_J\|_{1,1;2}\le\tfrac87+64e|J|,
\qquad \|V\|_{1,1;2}\le\nu:=2\alpha+16e.
\end{equation}
No extensive finite-volume operator norm is required to be uniformly small.

\subsection*{External gap input and finite-space application}
We use the following application of Theorem~3.9(a) of Ref.~\cite{teufel}, whose conclusions are specified through its Theorem~3.1: an even pure product-ground interaction with uniform local interaction bounds and GNS excitation-count coercivity admits, under a sufficiently small even local perturbation, a pure transported gapped branch and quasi-local spectral flow. Its constants depend on geometric growth, onsite dimension, locality bounds and the coercivity data. This is the product-state version; the starting state need not be a Gaussian vacuum.

Our model has four onsite modes, an even pure product, the coercivity in Eq.~\eqref{eq:scoercivity}, and the bounds in Eq.~\eqref{eq:snorms}. Thus for the finite positive theorem constant $C_*$ we may take
\begin{equation}\label{eq:sgapinterval}
t_{\rm gap}=\frac{3/4}{4C_*\nu},\qquad
\Delta(t)\ge\tfrac34-C_*\nu|t|\ge\tfrac9{16}
\quad (|t|\le t_{\rm gap}).
\end{equation}
The constant is not numerically evaluated. On $\mathbb Z^2$ this produces a selected pure ground-state branch $\omega_t$ with a full GNS gap. It does not establish uniqueness among all algebraic ground states in other representations.

The source setting is a countable metric space and includes finite spaces. A torus with both periods at least three, equipped with its graph metric, has the same uniform polynomial ball-growth bound, onsite dimension, interaction bounds and defect coercivity. Applying the theorem separately to each such space gives a common interval and gap. In finite CAR, a pure-state GNS representation is the full Fock representation. Its gap inequality, applied to an operator taking the ground into any other vector, excludes a second ground vector and controls neutral and charged excitations alike. This is a separate finite-space application, not an inference from a bulk GNS gap. Tori with merged or duplicate nearest-neighbor edges are excluded from this convention.

\subsection*{Foundational interfaces and dependency disclosure}
The cited preprint refers to its in-preparation companion not only for lossless polynomial propagation, but also in Proposition A.4 in Appendix A.2 for cocycle existence and convergence and Lemma A.6 in Appendix A.3 for commutator and core estimates. We do not claim that companion was obtained or published. The following standard finite-range replacements provide the interfaces needed in this application; they do not reprove the preprint's gap normal-form/coercivity theorem.

For even generators with all rooted polynomial interaction norms, choose a summable convolution weight $F(r)=(1+r)^{-p}$ with $p$ sufficiently large. The graded Lieb--Robinson iteration~\cite[Sections~3--4]{nsy} and Duhamel comparison bound the difference of two finite-region cocycles on a local observable by commutators with omitted interaction terms. A fixed-neighborhood split and the uniformly summable tail make this difference tend to zero on compact coupling intervals. Finite-volume unitary cocycles therefore converge in norm on local observables, extend isometrically to the CAR algebra, preserve parity, and satisfy the cocycle equation. Reversing the coupling interval gives their inverse. The same estimate proves uniqueness and convergence under local coefficient convergence with common rapid rooted bounds. No endpoint polynomial exponent has to be preserved.

For the finite-range physical generator, the local algebra is a core. To see this in graph norm, smooth an observable with a compactly supported smooth physical-time kernel. Its generator is obtained by differentiating the kernel. Approximate the original observable in norm by local observables before smoothing; both the smooth operators and their generators converge. Lieb--Robinson locality makes a smoothed local operator's tails rapidly small over the bounded time window. Truncating those tails gives local graph-norm approximants, since the finite-range derivation costs only a polynomial support-volume factor. Shrinking the smoothing window recovers any observable in the generator domain. This includes odd observables because the Hamiltonian interaction is even. In finite volume the core issue is immediate. For clarity use $\delta(A)=\sum_X[\Phi(X),A]$, so $\partial_u\tau_u(A)=i\tau_u(\delta(A))$. In any invariant ground-state GNS representation, the positive implementing Hamiltonian $L$ satisfies
\begin{equation}\label{eq:sgnscore}
L\pi(A)\Omega=\pi(\delta(A))\Omega\qquad(A\in\mathcal A_{\rm loc}).
\end{equation}
The closed derivation's resolvent and its local graph core imply that $(\delta+i)\mathcal A_{\rm loc}$ is norm dense in the CAR algebra. Cyclicity makes $(L+i)\pi(\mathcal A_{\rm loc})\Omega$ dense in the GNS Hilbert space. Hence these local vectors are an operator core for $L$ and a form core for its positive quadratic form. This supplies the stated GNS interface, not a reproof of the external gap theorem. The unperturbed form-domain input is already explicit in Eq.~\eqref{eq:scoercivity}. No free-fermion coordinate change is used, since the ground starts as a product.

\subsection*{Locality norms and finite-order dynamics derivatives}
For an operator centered at $x$, define
\begin{equation}
\operatorname{loc}_{x,p}(A)=\|A\|+
\sup_{R\ge0}(1+R)^p\inf_{B\in\operatorname{CAR}(B_R(x))}\|A-B\|.
\end{equation}
Rapid localization means finiteness for every $p$. Parity projection makes approximants to odd $A$ odd without increasing their error. Disjoint odd operators anticommute. For an even interaction, put
\begin{equation}
\|\Psi\|_{p,k}=\sup_x\sum_{X\ni x}|X|^k(1+\operatorname{diam}X)^p\|\Psi(X)\|.
\end{equation}
If all such rooted norms are finite, the derivation
$\delta_\Psi(A)=\sum_X[\Psi(X),A]$ preserves rapid localization. A dyadic-shell proof makes the loss explicit: a radius-$2^n$ shell has a volume cost $O(2^{nd})$, while terms reaching beyond a larger test ball are controlled by an interaction spatial moment. Input and interaction weights at $p+2d+3$, with one extra support moment, suffice for a $p$-localization estimate. The surplus absorbs both spatial sums. Even interaction terms commute with disjoint odd operators, so this argument includes odd sources.

Let physical time be $u$ and coupling be $t$. Work first in finite volume on a compact gapped interval $I$. The finite-range graded LR bound gives approximants to $\tau_u^t(A_X)$ supported in $X$ enlarged by $v|u|+\ell$, with excess-radius error bounded by $C|X|\|A_X\|e^{-a\ell}$, uniformly in $t$. For odd sources take dynamics restricted to nested balls as the approximants. They remain odd and obey the boundary-comparison LR estimate; an even-only averaging formula is not required.

For $n\le3$, Duhamel differentiation is $n!$ times an $n$-simplex integral with $n$ insertions of $i\delta_V$ and $n+1$ evolution segments. The sum of the segment durations is $|u|$, and the simplex volume is $|u|^n/n!$. Decompose the undifferentiated evolution factors into these fixed local shells; do not differentiate an arbitrary best approximant. On a shell supported in $S$,
\begin{equation}
\|\delta_V(A_S)\|\le2\|V\|_{0,0}|S|\|A_S\|,
\end{equation}
and support grows only by the fixed interaction range $R_0$. Across a composed term its support is contained in
$X^{(v|u|+nR_0+\sum_j\ell_j+O(n))}$. Uniform polynomial growth gives
$|X^{(R)}|\le C|X|(1+R)^d$.
There are at most $2n+1$ support-volume factors before harmless enlargements; together with the simplex volume they cost a finite power of $1+|u|+\sum_j\ell_j$. Grouping the finitely many shell radii adds only a polynomial multiplicity. Absorbing those radius polynomials into a weaker exponential gives
\begin{equation}\label{eq:sshell}
\begin{gathered}
\partial_t^n\tau_u^t(A_X)=\sum_{\ell\ge0}A_{n,\ell}(u,t),\qquad
\operatorname{supp}A_{n,\ell}\subset X^{(v|u|+nR_0+C_n+\ell)},\\
\|A_{n,\ell}(u,t)\|\le C_n|X|^{q_n}\|A_X\|
(1+|u|)^{P_n}e^{-a_n\ell},\qquad n\le3.
\end{gathered}
\end{equation}
Finite $q_n,P_n$ and $a_n>0$ are uniform in volume; the deliberately loose choice $P_n=(2n+2)(d+1)$ suffices after increasing constants. The same argument uses $|u|$ for negative time. These polynomial time bounds, not an exponentially growing time estimate, will be integrated against spectral filters. The estimates and Duhamel comparison also give convergence of finite-volume derivatives uniformly on compact coupling intervals, hence actual $C^3$ regularity of the local limit. No uniform complex-analytic radius is asserted.

\subsection*{Spectral inverse filters and the exact Green matrix}
Fix a common full gap $\Delta>0$. Choose real even smooth $\chi(E)$ equal to zero for $|E|\le\Delta/4$ and one for $|E|\ge\Delta/2$. Define
\begin{equation}
f_\eta(E)=\frac{\chi(E)}{i\eta-E},\qquad
f_\eta(E)=\int_{\mathbb R}w_\eta(u)e^{iuE}\,du,
\qquad \eta\in\mathbb R,
\end{equation}
with $f_\eta=0$ in the cutoff neighborhood. Although its $1/E$ tail is not absolutely integrable in frequency, $f_\eta$ and every frequency derivative are in $L^2$, uniformly in $\eta$: the denominator is bounded below by $|E|$ away from zero, and cutoff derivatives are supported away from zero. Plancherel and weighted Cauchy--Schwarz give
\begin{equation}\label{eq:sfiltermoments}
\sup_\eta\int_{\mathbb R}(1+|u|)^m|w_\eta(u)|\,du
\le C_m\sup_\eta\sum_{j=0}^{m+1}\|\partial_E^jf_\eta\|_2<\infty
\end{equation}
for every integer $m\ge0$. Thus $w_\eta$ is an actual integrable kernel, and its Fourier identity holds for the continuous representative of $f_\eta$; no absolutely convergent frequency integral is assumed.

The filtered observable
\begin{equation}
\mathcal R_{t,\eta}(A)=\int_{\mathbb R}w_\eta(u)\tau_u^t(A)\,du
\end{equation}
is rapidly localized when $A$ is local. Equations~\eqref{eq:sshell}--\eqref{eq:sfiltermoments} permit three coupling derivatives at zero frequency and two uniformly in $\eta$. For the tail at radius $R$, split $|u|$ at $R/(4v)$, absorbing small radii and fixed derivative ranges into constants. The short-time piece has an exponentially small spatial tail; the long-time piece is bounded by arbitrarily high filter moments. This proves rapid localization with uniform constants, not merely norm differentiability.

In the full ground-state GNS representation, an outgoing particle excitation of energy $E\ge\Delta$ is multiplied by $(i\eta-E)^{-1}$, while a ground-to-hole matrix element is multiplied by $(i\eta+E)^{-1}$. Consequently
\begin{equation}\label{eq:sexactgreen}
G_t(i\eta;xa,yb)=\omega_t\!\left(\{c_{xa},\mathcal R_{t,\eta}(c_{yb}^\dagger)\}\right).
\end{equation}
This gives both complete Lehmann terms with the hole in electron coordinates. It uses every canonical orbital and every charged state reached by them, with no post-dressing half-density assumption and no one-defect truncation.

\subsection*{Spectral-flow derivatives and summability}
Write $\omega_t=\omega_0\circ\beta_t$ for the even quasi-adiabatic spectral flow. Its generator is a time filter with every polynomial moment applied to the local perturbation terms under the full physical dynamics. Equation~\eqref{eq:sshell} gives rapid tails for that generator's required coupling derivatives. For a shell of radius $R$, at most $C(1+R)^d$ source centers meet a fixed root, the $k$th support moment costs $(1+R)^{dk}$, and a spatial weight costs $(1+R)^p$. Choosing shell decay exponent $N>d(k+1)+p+1$ makes the radial sum converge. The generator and its derivatives therefore have all rooted polynomial norms, uniformly on the smaller compact interval
\begin{equation}\label{eq:siinterval}
I'=[-\tau,\tau],\qquad \tau=t_{\rm gap}/2.
\end{equation}
Generator derivatives through order two suffice for $C^3$ of the automorphism. Differentiating its coupling evolution gives finite sums of flows and derivations; the localization rule above pays their finite polynomial losses. The standard cocycle construction described earlier consequently preserves rapid localization and its derivatives on this bounded interval.

\paragraph{Spectral-flow localization lemma.}
Let $\Psi_t$ be the even interaction generating $\beta_t$. The shell construction just given yields, for every finite $p,k$,
\begin{equation}\label{eq:sflowgenerator}
\sup_{t\in I'}\|\partial_t^j\Psi_t\|_{p,k}<\infty,\qquad 0\le j\le2.
\end{equation}
Consequently for every $p$ and $0\le n\le3$ there are finite $p'$ and $C_{p,n}$, independent of volume and center $x$, such that for fixed rapidly localized $A_x$,
\begin{equation}\label{eq:sflowlocalization}
\sup_{t\in I'}\operatorname{loc}_{x,p}(\partial_t^n\beta_t(A_x))
\le C_{p,n}\operatorname{loc}_{x,p'}(A_x).
\end{equation}
Indeed the rooted generator bounds give rapid cocycle locality by the graded LR iteration; each differentiated cocycle adds finitely many derivations with the polynomial index loss described above. Up to three derivatives therefore require only finitely larger $p'$. The constants and index loss are not claimed optimal. For coupling-dependent inputs apply this estimate term by term in Leibniz's rule.

The operators
$A_{xa}(t)=\beta_t(c_{xa})$ and
$B_{yb}(t)=\beta_t(\mathcal R_{t,0}(c_{yb}^\dagger))$
and their derivatives through order three are odd and rapidly localized at their respective centers. Move $\beta_t$ onto both factors in Eq.~\eqref{eq:sexactgreen}. At separation $r$, approximate each differentiated factor by an odd operator in a ball of radius $r/3$. Their supports are disjoint, so their anticommutator vanishes. The two approximation errors and Leibniz's rule imply, for every $N$,
\begin{equation}
|\partial_t^nG_t(0;xa,yb)|\le C_{n,N}(1+\operatorname{dist}(x,y))^{-N},
\qquad n\le3,\quad t\in I'.
\end{equation}
Taking $N>M+d$ gives all weighted spatial sums. The same argument holds for $n\le2$ uniformly in imaginary frequency. The norm of a four-orbital block is at most four times its largest entry; hence these estimates bound the complete matrix in the spatial Schur norm and, after absolutely convergent Fourier transformation, in Bloch supremum norm.

In particular the following constants are finite:
\begin{equation}\label{eq:sconstants}
\begin{aligned}
C_2&=\tfrac12\sup_{s\in I',\eta\in\mathbb R}\sum_r
 \|\partial_s^2G_s(i\eta;0,r)\|,\\
C_3&=\tfrac16\sup_{s\in I'}\sum_r
 \|\partial_s^3G_s(0;0,r)\|.
\end{aligned}
\end{equation}
They are not numerically evaluated. Weighted sums also permit arbitrary fixed momentum derivatives. Taylor's integral remainder is applied after summability has been proved, so it yields the full imaginary-axis quadratic remainder in the article.

\subsection*{Torus-to-bulk interface and charge conjugation}
Take tori with both periods tending to infinity and one common gap filter. Their finite-range Hamiltonians agree with the infinite model on every fixed neighborhood for sufficiently large periods. LR comparison gives convergence of local physical dynamics on bounded time intervals; the common filter moments control the long-time tail. The rooted shell estimates and nonautonomous Duhamel comparison give convergence of the local spectral-flow generators and cocycles. Starting product states agree locally, so selected finite-volume ground expectations converge to the same bulk branch. Equation~\eqref{eq:sexactgreen} gives convergence of each fixed-separation Green entry.

Choose centered representatives for torus displacements and pad each finite kernel by zero outside that region. The uniform rapid spatial bounds dominate these kernels by a common summable tail. Pointwise convergence plus dominated convergence therefore gives $\ell^1$ convergence to the bulk kernel. Fourier sums converge uniformly in the fixed four-orbital frame; weighted tails give the same for any fixed number of momentum derivatives. At allowed torus momenta these sums are the actual finite-volume Green matrices. Off-grid interpolation is only a convergence device. The continuous Chern bundle belongs to the bulk Bloch family, not to a finite grid.

Translations and $U(1)$ rotations commute with dynamics, filtering and the selected spectral flow. The global charge conjugation obeys
$\mathcal CH(t)\mathcal C^{-1}=H(-t)$. Finite-volume uniqueness identifies the reflected branch; the preceding local limit retains it in the bulk. Equivalently use a common real odd quasi-adiabatic filter and the same initial product. In real-space electron coordinates, antiunitarity exchanges particle and hole inverse terms; complex conjugation and Hermiticity restore the original electron order. The required hole transpose then gives
\begin{equation}
G_{-t}(0;xa,yb)=-G_t(0;xa,yb),
\end{equation}
with no additional transposition or momentum reflection. Thus $G_0(0)=G''_0(0)=0$. The exact finite-graph derivative in Section~\ref{supp:response} passes through the summable local limit and is $\alpha h(k)$. Equation~\eqref{eq:sconstants} now proves
\begin{equation}
\sup_k\|G_t(0,k)-\alpha t h(k)\|\le C_3|t|^3\qquad(t\in I').
\end{equation}
This uses $C^3$ regularity, not thermodynamic complex analyticity.

\subsection*{Topological margin and scope}
Choose any positive $t_{\rm top}<\min\{\tau,\sqrt{\alpha/(2C_3)}\}$, omitting the second restriction when $C_3=0$. For $0<t<t_{\rm top}$, since $\min|\operatorname{spec}h(k)|=1$,
\begin{equation}
\min_{k}\min|\operatorname{spec}G_t(0,k)|
\ge\alpha t-C_3t^3\ge\alpha t/2>0.
\end{equation}
The straight Hermitian homotopy to $\alpha t h(k)$ is uniformly invertible. With orientation $dk_x\wedge dk_y$ and
$\operatorname{Ch}(P)=(2\pi i)^{-1}\int\operatorname{tr}P[\partial_xP,\partial_yP]\,d^2k$,
the positive active band of $-d\cdot\sigma$ is the negative band of $d\cdot\sigma$ and has Chern number $-1$. Indeed $d/|d|$ has north-pole preimage $(0,0)$ with positive Jacobian and degree $+1$. The spectator contributes a constant positive line. This proves the stated full four-electron Green Chern number.

The selected many-body state remains linked to the product by a gapped, charge-preserving quasi-local path. The Green margin, rather than the many-body gap, closes at the product limit. No nonzero Hall response, nontrivial many-body phase, algebraic ground-state uniqueness across representations, or numerical connected hopping threshold follows. At scale $s=\alpha t$, the static rational target differs from $s h$ by at most $27s^3/(1-9s^2)$ for $3s<1$, since $\|h\|\le3$. This permits a shrinking-scale static comparison, not reproduction of the fixed $s=1/20$ comparator or an all-frequency identity.

The FK/You atom, graded locality and spectral-flow machinery, and earlier local Green-zero phenomena are prior art. In particular the fermion-plus-bond-spin construction of Ref.~\cite{bollmann} is a relevant local-model predecessor, not the present four-canonical-mode degree-four model. No claim of the first local example or the first Green/response mismatch is made. The contribution is the specified density-assisted coefficient and the complete-electron construction with its stated analytic and external-theorem dependencies.

\section*{Availability}
The mathematical supporting material is included in Sections~\ref{supp:S1}--\ref{supp:connected} of this manuscript, including the transfer tables, response and dimer derivations, and the proof details for the connected Green result. The source archive contains the LaTeX and figures used to compile the article and its appendices.

\end{document}